\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=137mm,textheight=210mm,centering,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,enumitem,xcolor,fancyhdr,tikz}
\usepackage{hyperref}
\definecolor{ink}{RGB}{23,55,83}
\definecolor{sea}{RGB}{0,101,87}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=sea,citecolor=sea,
pdftitle={Undecidable Waring rank on a pencil over a fixed curve function field},
pdfsubject={Arithmetic of decompositions, local ranks and effective field extensions},
pdfauthor={},pdfcreator={LaTeX}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.7em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\OO}{\mathcal O}
\newcommand{\D}{\mathcal D}
\newcommand{\K}{\mathcal K}

\newcommand{\bQ}{\overline{\mathbb Q}}

\newcommand{\rat}{\dashrightarrow}
\newcommand{\ww}{\mathrm W}
\newcommand{\ttn}{\mathrm T}

\newcommand{\ce}{c.e.}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Res}{Res}

\DeclareMathOperator{\cdim}{cdim}

\DeclareMathOperator{\dom}{dom}

\DeclareMathOperator{\degp}{pdeg}

\title{\color{ink}\LARGE\bfseries Undecidable Waring rank on a pencil over a fixed curve function field}
\author{David Ganz \quad \textnormal{\small(contributor)}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix a suitable smooth projective curve $C/\Q$. For every $d\ge3$
there is a rational pencil $P+s v^d$ whose weighted Waring rank over
$\Q(C)$ takes two consecutive values as $s$ ranges over nonnegative
integers. The lower rank occurs on a complete computably enumerable
set. Tensor rank of the polarization agrees with Waring rank.
Every completion at a nontrivial absolute value gives the lower rank
for every $s$, as do two fixed extensions of degrees two and three.
The unordered schemes of geometric minimum decompositions are smooth,
geometrically integral and mutually isomorphic over $\bQ$.

For each oracle a multiquadratic extension of constants makes the
lower-rank set Turing equivalent to the oracle's jump. The running
maximum of the least geometric degree of minimum lists at successful
parameters eventually exceeds every computable function, even when
constants have cost zero. We also prescribe any first detecting
transcendence degree at least twelve in a higher-dimensional version.

The proof combines Li's simultaneous section theorem with a family
theorem for shortest Waring decompositions. Two fifth roots encode the
input. Binomial Thue uniqueness separates their root tests.
\end{abstract}
\clearpage
\tableofcontents

\section[Rank on one pencil]{Rank on one pencil}

An equation over a field can acquire a solution when the field is
enlarged. For a Waring decomposition there are three further questions.
Can one keep the polynomial fixed except for one coefficient? Can one
keep the geometry of the space of minimum decompositions fixed? Can
the answer over a function field differ from the answer in every one
of its completions? We will arrange all three conditions in a single
family with an undecidable rank problem.

We take $\N=\{0,1,\ldots\}$. All fields in rank statements contain
$\Q$. For a finite-dimensional vector space $V$ and $H\in\Sym^d V$
write $R_{\ww}(H;L)$ for its weighted Waring rank over $L$. A term
has the form $c u^d$ with $c\in L$ and $u\in V_L$. We regard $H$
as a polynomial on the dual space. The average over permutations
identifies $\Sym^d V$ with symmetric tensors in $V^{\otimes d}$.
Write $R_{\ttn}(H;L)$ for the ordinary tensor rank of the image,
allowing different vectors in the $d$ slots of each term. We use
arbitrary coefficients in the Waring problem even over fields in
which the $d$th-power map is not surjective.

\begin{thm}[Fixed curve and all completions]\label{main}
There exists a smooth projective geometrically integral curve
$C/\Q$ of genus at least two and index three with the following
property. Fix $d\ge3$. There exist a rational vector space $V$,
$P\in\Sym^d V$, $0\ne v\in V$ and $N\ge1$. Put
\[
                  H_s=P+s v^d,\qquad s\in\N .
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $H_s$ is concise and absolutely irreducible. For every
$L/\Q$ the ranks $R_{\ww}(H_s;L)$ and $R_{\ttn}(H_s;L)$ coincide.
Their common value $r_s(L)$ belongs to $\{N,N+1\}$.
\item The geometric minimum is $N$. The entire unordered schemes
of decompositions into $N$ nonzero weighted powers are smooth and
geometrically integral. They become mutually isomorphic over $\bQ$.
\item Over $F=\Q(C)$ the set
\[
                     \{s\in\N:r_s(F)=N\}
\]
is computably enumerable complete under many-one reductions.
In fact every computably enumerable subset of $\N$ occurs on an
arithmetic progression, with its given ordering.
\item For every nontrivial absolute value $w$ of $F$ and every
$s\in\N$,
\[
                         r_s(F_w)=N .
\]
Over every algebraic extension of $\Q$ and every extension of a
completion of $\Q$ the rank is independent of $s$.
\end{enumerate}
\end{thm}

The statement about algebraic extensions does not prescribe the
smaller value on all of them. Over $\Q$ all the ranks in the theorem
are $N+1$. Over $\bQ$ they are $N$. In particular we do not deduce
undecidability of rank over a number field.

A form is concise when it cannot be written using a proper subspace
of $V$. Equivalently its first contraction on $V^\vee$ is injective.
A choice of basis beginning with $v$ puts the entire parameter in
the coefficient of a single pure power. The same choice in every
slot of the polarization puts it in a single tensor entry. Such
a change of basis is independent of $s$.

\subsection{Agreement over all extensions}

A second use of the pencil concerns the quantifier over fields. Let
$\D$ denote the set of nonzero signed squarefree integers including
$1$. For $a\in\D$ put $K_a=\Q(\sqrt a)$, so $K_1=\Q$. A relation
$R\subseteq\N\times\D$ is called admissible here if
\begin{equation}\label{adm}
             (i,1)\in R\ \Longrightarrow\
             (i,a)\in R\quad\text{for all }a\in\D.
\end{equation}
We fix computable encodings of integers, finite tuples and finite
sets. A relation is computably enumerable, abbreviated \ce{}, if a
machine lists its elements, with repetitions allowed. A search for a
witness that halts exactly on the positive instances gives such a list
by dovetailing.

\begin{thm}[Quadratic constants]\label{table}
The pencil of Theorem~\ref{main} can be chosen with a fixed
$s_*\in\N$ such that $r_{s_*}(L)\le r_s(L)$ over all fields $L/\Q$.
For every $s$ and $a\in\D$,
\begin{align}
 r_s(K_a(C))=N \quad\Longleftrightarrow\quad&
 r_s(L)=r_{s_*}(L)\ \text{for every }L/K_a . \label{eq:all}
\end{align}
For each admissible \ce{} relation $R$ there are integers $b>0$,
$c\ge0$ such that
\begin{equation}\label{tableformula}
                r_{bi+c}(K_a(C))=N
        \quad\Longleftrightarrow\quad(i,a)\in R .
\end{equation}
The full rank-$N$ table on the left with $s$ unrestricted is itself
\ce{} and admissible.
\end{thm}

The two polynomials in \eqref{eq:all} differ by a single weighted
power if $s\ne s_*$. In the negative case the comparison fails at
transcendence degree one, although it holds in every algebraic
extension of $K_a$. The table condition is necessary because a
decomposition survives extension of scalars.

\subsection{Further results and the proof}

Section~\ref{sec:constants} identifies the full dependence on
multiquadratic constant fields. In Section~\ref{sec:jump} we construct
fields indexed by sets $X\subseteq\N$ over which the rank-$N$ set has
the Turing degree of $X'$. The coefficients of the pencil still lie
in $\Q$. We also obtain a completeness theorem for inclusion and
equality of field profiles.

Sections~\ref{sec:cost}--\ref{sec:growth} measure the complexity of
a witness over the function field. If a direction of a summand
defines a map $C\to\PP(V)$, we charge its degree with respect to
$\OO(1)$. Arbitrarily large rational constants have cost zero. The
largest, up to parameter $x$, of the minimum costs for rank-$N$
instances eventually exceeds every total computable function of $x$.
The statement concerns a running maximum.

Sections~\ref{sec:high}--14 give the same
arithmetic rank tables with first detection at any transcendence
degree $n\ge12$. A simultaneous local anisotropy argument over the
constant extensions is needed there. The curve case does not require
this argument.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small,align=center},node distance=9mm]
\node[draw=ink,rounded corners,inner sep=6pt] (t) at (0,0)
{integer parameter $s$\\two tagged fifth roots};
\node[draw=ink,rounded corners,inner sep=6pt] (k) at (6,0)
{constant field $K$\\square roots present in $K$};
\node[draw=sea,rounded corners,inner sep=6pt] (e) at (3,-1.9)
{a root condition in $KT_s$};
\node[draw=sea,rounded corners,inner sep=6pt] (m) at (3,-3.5)
{a section over $C_{KT_s}$};
\node[draw=ink,rounded corners,inner sep=6pt] (n) at (3,-5.75)
{a split minimum list over $K(C)$};
\draw[->,thick] (t)--(e);
\draw[->,thick] (k)--(e);
\draw[<->,thick] (e)--node[right]{Li's theorem} (m);
\draw[<->,thick] (m)--node[right]{restriction of scalars\\and rank realization} (n);
\end{tikzpicture}
\caption{The variety providing the section is fixed before $s$ is
chosen. The extension $KT_s$ enters the affine family through a
finite algebra depending on $s$.}
\label{fig:route}
\end{figure}

\subsection{Relation to previous work}

Denef's theorem on rational function fields \cite{Denef} and the
work of Moret-Bailly \cite{MB} establish broad undecidability
results for Diophantine problems over function fields in
characteristic zero. In particular the ability to vary coefficients
in a function field makes elliptic constructions available.
The inputs to our rank problems are rational. This distinction is
essential. For instance a nonempty affine variety defined over
$\Q$ with a point over $\Q(t)$ has a rational point, by specializing
away from finitely many poles. Our curve has no rational point.

For general tensors, H{\aa}stad \cite{Hastad} established hardness
of rank and Schaefer and \v Stefankovi\v c \cite{SS} related its
complexity to the existential theory of the field. An arbitrary
system of equations need not have fixed size, so a separate
uniformity issue arises in obtaining one fixed pencil. Here we use
the family theorem of \cite[Theorem 1.3]{Waring}, which gives
control of the entire scheme and equality of two ranks. Equality
between ordinary and symmetric ranks for these particular forms
cannot be assumed for arbitrary tensors, even in characteristic
zero \cite{Lovitz}. The classical geometric background on varieties
of sums of powers includes \cite{RS,IK,BCCGO}. We keep the open
space of actual decompositions. Taking the closure of the supports
can add boundary points to an arithmetic problem.

Li \cite{Li} realizes root conditions as compression conditions for
a fixed variety as the number field varies. His construction
also gives applications to multiquadratic fields. His companion
paper \cite{LiFamily} studies a family with a varying rational
parameter. We fix a single fibre of \cite{Li}, vary two radical
extensions by affine functions, and transfer this variation to a
family of constant geometric type. This makes it possible to use
one and the same test function field for every row of an arbitrary
enumerable table. The coding by two roots uses Bennett's theorem
\cite{Bennett}. The use of a stage coordinate in the same list is
needed only for the quantitative result.

We treat \cite[Theorem 1.1]{Li} and
\cite[Theorem 1.3]{Waring} as mathematical inputs. Both are recent
preprints. The quantitative result uses further parts of the
construction in \cite{Li}, specified in Section~\ref{sec:read}.
We state the separate consequences needed from each input so that
the conclusions depending on them can be distinguished.

\section[Two independent fifth roots]{Two independent fifth roots}

We need finite extensions indexed by all $s\in\N$. Their degrees
must be prime to three. After changing constants, each pair of
defining equations should still be soluble precisely in its own
field among the fields in the list. This is stronger than asking
for distinct extensions of $\Q$.

\subsection{The allowed constants}

Let $\K$ be the class of algebraic subextensions $K/\Q$ in $\bQ$
such that every finite subextension has degree prime to $15$.
For instance, every subfield of the compositum of the quadratic
fields lies in $\K$. Indeed, each of its finite subextensions is
contained in a finite multiquadratic field, of degree a power of two.
We will use this smaller class separately in higher dimension.

For $s\in\N$ define
\begin{equation}\label{tags}
 m_s=21s+1,\qquad u_s=3m_s,\qquad w_s=7(m_s+1).
\end{equation}
Choose fifth roots $\alpha_s,\beta_s$ of $u_s,w_s$ in $\bQ$ and put
\[
       T_s=\Q(\alpha_s,\beta_s),\qquad E_s(K)=KT_s .
\]
The assertions below hold for any choices of the two roots. By
$[a]_F$ in the proof we mean the class of $a\in F^\times$ modulo
fifth powers. The subscript will be suppressed when $F=\Q$.

\begin{lem}\label{classes}
For $K\in\K$ and $F=K(\zeta_5)$ the map
\[
           \Q^\times/\Q^{\times5}
             \longrightarrow F^\times/F^{\times5}
\]
is injective. The classes of $u_s,w_s$ in either group are linearly
independent over $\F_5$.
\end{lem}
\begin{proof}
If a rational number acquires a fifth root, it already does so
over $K_0(\zeta_5)$ with $K_0$ a finite subextension of $K$.
Its degree $e$ over $\Q$ divides $4[K_0:\Q]$. Taking norms shows
that the $e$th power of the number is a rational fifth power, and
$\gcd(e,5)=1$. This proves the injection.

Use normalized rational valuations $\nu_3,\nu_7$. Since
$m_s\equiv1$ and $m_s+1\equiv2$ at both primes, we have
\begin{equation}\label{matrix}
  \begin{pmatrix}\nu_3(u_s)&\nu_3(w_s)\\
                 \nu_7(u_s)&\nu_7(w_s)\end{pmatrix}
       =\begin{pmatrix}1&0\\0&1\end{pmatrix}.
\end{equation}
Reduction modulo five gives the independence assertion over $\Q$.
\end{proof}

We spell out the Kummer argument to keep track of which field admits
the two valuation computations. General Kummer theory is treated in
\cite{LangAlgebra,MilneFT}.

\begin{lem}\label{kummer}
For $K\in\K$ the natural map
\[
 K[X,Y]/(X^5-u_s,Y^5-w_s)\ \longrightarrow\ E_s(K)
\]
is an isomorphism, and $[E_s(K):K]=25$.
If a nonzero rational $z$ has a fifth root in $E_s(K)$ then
$[z]$ is in the span of $[u_s]$ and $[w_s]$.
\end{lem}
\begin{proof}
Work first over $F=K(\zeta_5)$. The splitting field $FT_s/F$
has group embedding in $\mu_5^2$ by its action on the two roots.
If the image were proper, some nonzero pair $(i,j)$ modulo five
would give a character trivial on that image. Then
$\alpha_s^i\beta_s^j\in F$. Taking fifth powers contradicts
Lemma~\ref{classes}. Thus the group is all of $\mu_5^2$ and the
twenty-five monomials
\[
                  \alpha_s^i\beta_s^j,\qquad 0\le i,j<5 ,
\]
are a basis. They span by reduction of powers and the degree gives
independence. Independence over $K$ follows, proving the first
assertion. In particular the same quotient over $\Q$ presents
$T_s$, and $K\otimes_{\Q}T_s=E_s(K)$.

A nonzero element of $FT_s$ with fifth power in $F$ is an
eigenvector for every element of the group, because the ratio of a
conjugate to that element is a fifth root of unity. The basis
monomials have distinct characters. Thus the element is an $F$-scalar
times just one monomial. Taking fifth powers and using injectivity
on rational classes proves the last assertion.
\end{proof}

\subsection{Recovering the exact index}

\begin{prop}[Separation of parameters]\label{rigid}
Let $s,t\in\N$ and $K\in\K$. The two polynomials
\[
                    Z^5-u_t,\qquad Z^5-w_t
\]
both have roots in $E_s(K)$ if and only if $s=t$.
Moreover a rational number has a square root in $E_s(K)$ if and
only if it has a square root in $K$.
\end{prop}

\begin{proof}
Suppose both fifth roots exist. Lemma~\ref{kummer} gives two linear
combinations of the rational classes for $s$. The two coordinates
of each linear combination are read off by \eqref{matrix},
\emph{over the rationals}. In particular the combination giving
$u_t$ has coordinates $(1,0)$ and the one giving $w_t$ has
coordinates $(0,1)$. Thus
\[
                   m_t/m_s,\quad (m_t+1)/(m_s+1)
                 \quad\text{belong to }\Q^{\times5}.
\]
For a positive integer its fifth-power-free part is the integer
obtained by reducing all prime exponents to the interval $[0,4]$.
The displayed ratios imply equal fifth-power-free parts in each
pair. Write
\[
\begin{array}{ll}
 m_s=A x^5,     & m_s+1=D y^5,\\
 m_t=A X^5,     & m_t+1=D Y^5
\end{array}
\]
with positive integers $A,D,x,y,X,Y$. Bennett's uniqueness theorem
\cite{Bennett} states that for fixed positive integers $a,b$ and
$n\ge3$ the equation
\[
                         |a z^n-b z'{}^n|=1
\]
has at most one solution in positive integers $z,z'$. Apply it
to $a=A,b=D,n=5$. We obtain $(x,y)=(X,Y)$ and hence $s=t$.
The reverse implication is immediate from the generators.

Finally a quadratic extension of $K$ cannot be a subextension of
$E_s(K)$ by the odd degree in Lemma~\ref{kummer}. This also handles
negative rational radicands, and zero is automatic.
\end{proof}

\begin{rem}
The constants $3,7$ play two roles. They distinguish the two
classes and provide a root test that always fails over $\Q$.
The factor $21$ keeps their valuations fixed even at $s=0$, where
the two radicands are $3$ and $14$. The uniqueness theorem is
used after removing fifth powers. Without it the two rational
classes would retain only residues of prime exponents, which do
not recover an arbitrary positive integer individually.
\end{rem}

\begin{cor}\label{constantfield}
If $B/\Q$ is geometrically integral, then for every $K\in\K$
\[
               K(B)\otimes_\Q T_s=E_s(K)(B).
\]
In particular this tensor product is a field.
\end{cor}
\begin{proof}
For an affine integral open with coordinate ring $D$ the base
change $D\otimes_\Q E_s(K)$ is a domain. Localizing first over
$D\otimes_\Q K$ gives a domain of dimension $25$ as a vector space
over $K(B)$, hence a field. It is the fraction field of the base
change, as required.
\end{proof}

\section[One list and one curve]{One list and one curve}

The root tests will include a stage of enumeration as well as a
parameter and a constant-field condition. The stage is unnecessary
for computable enumerability. It will ensure that a small-degree
witness cannot represent a very late output.

\subsection{An enumeration with a time convention}

Fix an effective enumeration of machines listing pairs $(i,a)$ in
$\N\times\D$. A malformed output is ignored. Machines may run
forever, stopping machines can be regarded as idle afterwards, and
we use a model in which writing an output costs at least one step.
Let $R_e$ be the output relation of machine $e$ closed under
\eqref{adm}. Every admissible \ce{} relation occurs. Define
\begin{align}
     \lambda(e,i)&=2^e(2i+1)-1,  \label{lambda}\\
     U(\lambda(e,i),a)&\ \Longleftrightarrow\ (i,a)\in R_e .
                                                        \label{univ}
\end{align}
Removing the exact power of two from $s+1$ recovers $e$ and $i$.
Thus the indexing is bijective, and for fixed $e$ it is affine with
slope $2^{e+1}$.

Choose an increasing finite-stage approximation $U_h$ to $U$.
At stage $h$ simulate machines $e\le h$ for $h$ steps, include
their valid outputs, and include for each output with $a=1$ the
first $h$ consequences in a fixed enumeration of $\D$. In this
definition one may retain all earlier outputs. We will use
\begin{equation}\label{stage}
 (\lambda(e,i),a)\in U_h
 \ \Longrightarrow\
 \begin{array}{l}
 \text{machine } e \text{ printed }(i,a)\text{ or }(i,1)\\
 \text{within its first }h\text{ steps}.
 \end{array}
\end{equation}
In particular there is no need to evaluate whether a whole row is
empty when constructing $U_h$.

Define a single list of integer four-tuples
\begin{equation}\label{list}
    \mathcal W=\{(u_t,w_t,a,h): (t,a)\in U_h\}.
\end{equation}
We use it with four monic polynomials in $Z$,
\begin{equation}\label{tests}
              Z^5-A,\qquad Z^5-A,\qquad Z^2-A,\qquad Z-A .
\end{equation}
Each occurrence of $A$ denotes the corresponding entry of the row.
In a field $E$ let $\mathcal W(E)$ mean that some row passes all
four tests. That is, the polynomial in each position has a root
in $E$, with independent choices of roots.

For an algebraic field $K$ define its rational square classes by
\[
             S(K)=\{a\in\D:\sqrt a\in K\}.
\]
For $s\in\N$ put
\[
          D_s=\{a\in\D:U(s,a)\},\qquad
          \epsilon_s(K)=[D_s\cap S(K)\ne\varnothing] .
\]
We write $[\,\cdot\,]$ for the truth value of a condition.

\begin{lem}[Exact decoding]\label{decode}
For $K\in\K$, $\mathcal W(E_s(K))$ holds exactly when
$\epsilon_s(K)=1$. Every passing row has $t=s$ and $a\in S(K)$.
\end{lem}
\begin{proof}
The first two tests in \eqref{tests} force $t=s$ by
Proposition~\ref{rigid}. The third then tests membership in $S(K)$,
and the fourth is automatic. Conversely take $a\in D_s\cap S(K)$,
choose a stage with $(s,a)\in U_h$ and use that row.
\end{proof}

The fourth equation is automatic over every field, but
\eqref{list} still requires a correct fourth entry. In the geometric
construction below it is the integer occurring in the equation,
not a freely chosen root, that will measure the stage.

\subsection{The section theorem used here}

We recall the precise part of Li's realization theorem that is used
in constructing the pencil. We use the word \emph{index} for the gcd
of residue degrees of closed points of a proper variety. For a
geometrically integral proper variety $Y/E$ its canonical dimension
$\cdim(Y)$ is the least dimension of the image closure of a rational
self-map defined over $E$. We call $Y$ incompressible if this is
$\dim Y$.

\begin{thm}[Li, specialized form {\cite[Theorem 1.1]{Li}}]\label{li}
Fix $m\ge12$ and finitely many monic root tests of positive degree
as in \eqref{tests}. A computably enumerable list of integer rows
is allowed provided every row has a test lacking a rational root.
For such a list there exist a smooth projective geometrically
integral curve $C/\Q$ of genus at least two and index three, and a
morphism
\[
                          \pi:Y\longrightarrow C
\]
from a smooth projective geometrically integral $m$-fold of general
type, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item On algebraic extensions of $\Q$ and on extensions of
completions of $\Q$, $Y$ and $C$ have equivalent point existence.
\item For every number field $E$ of degree prime to three, the
morphism $\pi_E$ has a section exactly when some row passes over
$E$. In that case $\cdim(Y_E)=1$. Otherwise $Y_E$ is
incompressible.
\end{enumerate}
\end{thm}

For the use of this result, Li enumerates lists with repetitions and
works over a nonempty open subset of the parameter line. The
admissibility required there is automatic for \eqref{list}, since
$\nu_3(u_t)=1$. Pick any occurrence of this list outside the
finite exceptional set. The parameter of that fibre stays fixed.
We denote it by $\sigma$, to distinguish it from the $s$ varied in
our pencil. For the curve result take $m=12$.

\subsection{Sections and points over the curve field}

\begin{lem}\label{sect}
For $K\in\K$ and $E=E_s(K)$ one has
\begin{equation}\label{secteq}
     Y(E(C))\ne\varnothing
       \quad\Longleftrightarrow\quad
     \pi_E\text{ has a section}
       \quad\Longleftrightarrow\quad \epsilon_s(K)=1 .
\end{equation}
\end{lem}
\begin{proof}
Suppose first that $K/\Q$ is finite. The degree of $E$ over $\Q$
is $25[K:\Q]$, prime to three. Consequently $C(E)=\varnothing$,
since the degree of the image closed point of an $E$-point divides
$[E:\Q]$. An $E(C)$-point gives a rational map from $C_E$ to $Y_E$.
It extends everywhere by properness, using the discrete valuation
rings of the smooth curve at its closed points.

The composite with $\pi_E$ is an endomorphism of $C_E$. It cannot
be constant since $C(E)$ is empty and $E$ is algebraically closed
in $E(C)$. By Riemann--Hurwitz \cite[Chapter IV]{Hartshorne}, a
nonconstant endomorphism of a smooth curve of genus at least two in
characteristic zero has degree one. It is an automorphism by
normality. Precomposing the map to $Y_E$ with its inverse gives a
section. A section gives a point over the function field by evaluation
at the generic point. The remaining equivalence follows from
Theorem~\ref{li} and Lemma~\ref{decode}.

For an infinite $K$ write it as the directed union of finite
subextensions $K_0$. A point over $E(C)$ descends to
$E_s(K_0)(C)$ for some $K_0$, since a finite tuple of rational
functions uses only finitely many constants. A passing row likewise
descends to some $E_s(K_0)$. Either condition therefore gives a
section over a finite stage and then over $E$. Evaluation of a
section at the generic point works without change.
\end{proof}

\begin{rem}
The index is needed to rule out constant projections. Simply knowing
that $Y_E$ maps to $C_E$ would not make an arbitrary $E(C)$-point a
section. For example, if both have $E$-points, a constant map can give
a point of $Y$ over $E(C)$ with no information about the generic fibre.
\end{rem}

\section[Point comparison]{From one generic point to all extension fields}
\label{sec:compare}

We give a general argument that works equally well over a curve and
over the higher-dimensional varieties below. For a scheme $Z$ over a
field and an extension $L$ of that field write
\[
                         p_Z(L)=[Z(L)\ne\varnothing].
\]
Only existence is meant. Equality of these functions makes no
assertion about the sets of points or about a map between the schemes.

\subsection{Specialization over a smooth source}

We use the following form of the Lang--Nishimura lemma
\cite{LangPlaces,Nishimura}. A proof in the cases needed here will
also explain why indeterminacy loci create no exception in the rank
criterion.

\begin{lem}\label{ln}
Let $B$ be an integral variety over a field $k$ and $A$ proper over
$k$. Given a rational map $B\rat A$, every extension $L/k$ with a
smooth $L$-point of $B$ has an $L$-point of $A$, provided $B_L$ is
integral.
\end{lem}
\begin{proof}
Replace $k$ by $L$ and complete at a smooth rational point. The
completed local ring is $L[[x_1,\ldots,x_r]]$, with $r=\dim B$,
by the structure theorem for a smooth rational point
\cite{Matsumura}. The inclusion of the local ring in its completion
is injective. Thus the function field embeds into
\[
                L((x_1))\cdots((x_r)).
\]
A rational map gives a point over this latter field.
Successively apply the valuative criterion of properness and reduce
modulo the last variable. After $r$ specializations a point over
$L$ remains. In dimension zero the same argument starts with the
base field itself.
\end{proof}

\begin{prop}[A test using one function field]\label{test}
Let $B$ be smooth and geometrically integral, $A$ proper, and
$A\to B$ a morphism over $k$. For every extension $M/k$ the following
are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A(M(B))\ne\varnothing$.
\item There is an $M$-rational map $B_M\rat A_M$.
\item $p_A(L)=p_B(L)$ for all $L/M$.
\end{enumerate}
\end{prop}
\begin{proof}
The first two statements are two descriptions of the same generic
point. The map $A\to B$ gives one implication on field points.
Lemma~\ref{ln} supplies the other. Finally $B$ has its generic point
over $M(B)$, so the third condition gives the first.
\end{proof}

In (ii) the rational map need not be over $B_M$. This distinction
will be crucial for the higher-dimensional application. Even a
rational map that is constant on positive-dimensional subvarieties
gives all the implications on fields.

\subsection{An affine replacement}

Choose a projective embedding $Z\hookrightarrow\PP^r$. Define
\[
 Z^\circ=\{(z,H)\in Z\times(\PP^r)^\vee:z\notin H\}.
\]
The superscript denotes this incidence space throughout the paper.
It is not a choice of dense open subset of $Z$.

\begin{lem}\label{affine}
The scheme $Z^\circ$ is affine. Its projection to $Z$ is a Zariski
locally trivial bundle with fibre $\A^r$. It has the same point
predicate as $Z$, and preserves smoothness and geometric integrality.
\end{lem}
\begin{proof}
Use coordinates $[z_0:\dots:z_r]$ and $[h_0:\dots:h_r]$ on the
two projective spaces. The excluded divisor has equation
$\sum z_i h_i=0$, a hyperplane on the Segre embedding. Its
complement in the closed projective product is affine. On the
chart $z_j\ne0$, normalize $z_j=1$ and then scale the $h_i$ so that
$\sum z_i h_i=1$. The coordinates other than $h_j$ are free, and
the omitted coordinate is determined. This proves the claims.
\end{proof}

The construction is a simple instance of the affine bundle method
associated with Jouanolou \cite{Jouanolou}. Passing to an arbitrary
affine open instead can lose every point over a field of interest.
In the present application the point over a function field can land
in a special closed subset of $A$.

\subsection{An affine family over the parameter line}

Let $B$ and $A$ be smooth projective geometrically integral over
$\Q$ and let $A\to B$ be a morphism. In the first application take
$B=C$ and $A=Y$. Use an indeterminate $z$ and put
\begin{align*}
 u(z)&=3(21z+1),&w(z)&=7(21z+2),\\
 D&=\Q[z,1/(u(z)w(z))],&
 \Omega&=\Spec D .
\end{align*}
Define a finite algebra
\[
              \mathcal T=D[X,Y]/(X^5-u(z),Y^5-w(z)).
\]
It is finite free of rank $25$. The two partial derivatives
$5X^4,5Y^4$ are units, so the algebra is \'etale. At $z=s\in\N$
it specializes to $T_s$ by Lemma~\ref{kummer}. The letters $X,Y$
in this presentation are dummy variables.

Form the following scheme over $\Omega$ and then regard it as a
scheme over $\A^1_\Q$ by composition. Set
\begin{equation}\label{family}
 \mathcal X=B^\circ_D\times_D
       \Res_{\mathcal T/D}(A^\circ_{\mathcal T}).
\end{equation}
For an algebra $J$ the functor defining the second factor takes
$J$ to $A^\circ(\mathcal T\otimes_D J)$. See
\cite[Section 7.6]{BLR} for restriction of scalars. In this affine
situation one can describe the scheme directly.

\begin{prop}\label{etale}
The family $\mathcal X\to\A^1$ is affine of finite type, smooth
over $\Omega$ and empty off $\Omega$. For $s\in\N$ and every field
$L/\Q$,
\begin{equation}\label{xpoint}
    p_{\mathcal X_s}(L)
       =p_B(L)\prod_{M}p_A(M),
      \qquad L\otimes_\Q T_s=\prod_M M ,
\end{equation}
where the product on the right counts the field factors with their
multiplicities. Over a common finite \'etale cover of $\Omega$ the
family is the constant product
\begin{equation}\label{constantX}
                       B^\circ\times (A^\circ)^{25}.
\end{equation}
\end{prop}

\begin{proof}
Write a presentation for the affine coordinate ring of $A^\circ$.
For each generator, introduce $25$ scalar variables as coefficients
of the basis $X^iY^j$, $0\le i,j<5$. For each equation substitute
the corresponding linear combinations, reduce the products of basis
elements using the two defining equations, and set all $25$
coefficients to zero. For every $D$-algebra $J$ the basis remains
free after extension of scalars, so these coefficient equations
represent the required functor even for nonreduced $J$. Add the
equations of $B^\circ$ and a variable $h$ with
\[
                           h u(z)w(z)=1 .
\]
This gives an affine scheme of finite type over the whole line
with the specified open support. At $s$ the constant algebra is
\'etale and hence splits over $L$ as a finite product of fields.
Points over a product are tuples of points. Lemma~\ref{affine}
therefore gives \eqref{xpoint}.

For the geometric assertion first adjoin a primitive fifth root of
unity and then the two roots parametrized by $\mathcal T$. This
gives a finite \'etale surjective cover of degree $4\cdot25=100$.
On that cover each of the defining polynomials factors into five
linear factors with pairwise invertible differences. The Chinese
remainder theorem identifies the base-changed algebra with a product
of twenty-five copies of the base. This gives \eqref{constantX}
functorially. Smoothness descends under the cover, and the geometric
fibres on $\Omega$ are integral.
\end{proof}

The isomorphism over the cover explains the use of the word
\emph{isotrivial}. Specializing this one cover at different rational
parameters may give quite different extensions of $\Q$. The
degree bound $100$ does not assert that all specializations become
isomorphic over a single number field.

\subsection{What the affine family detects}

\begin{prop}\label{affinedetect}
Let $K\in\K$. For $A,B$ as above and $s\in\N$ we have
\begin{align*}
     \mathcal X_s(K(B))\ne\varnothing
       &\quad\Longleftrightarrow\quad
          A(E_s(K)(B))\ne\varnothing\\
       &\quad\Longleftrightarrow\quad
          p_{\mathcal X_s}(L)=p_B(L)
                   \quad\text{for all }L/K .
\end{align*}
If $p_A=p_B$ on a class of fields stable under finite extensions,
then $p_{\mathcal X_s}=p_B$ on the same class for every $s$.
\end{prop}

\begin{proof}
The product in \eqref{xpoint} has one field factor for $L=K(B)$,
by Corollary~\ref{constantfield}. The generic point supplies the
$B$-factor. For the second implication suppose the middle condition
holds. Each field $M$ in \eqref{xpoint} for $L/K$ receives a
unital map from $K\otimes_\Q T_s=E_s(K)$. It is an embedding.
If $B(L)$ is nonempty then so is $B(M)$, and
Proposition~\ref{test} gives $A(M)\ne\varnothing$. Thus all
factors are nonempty. The converse follows by taking $L=K(B)$.
The last assertion uses only the finiteness of the factors over $L$
and the same implication from $B(L)$.
\end{proof}

In particular, \eqref{secteq} proves for $B=C$, $A=Y$ that
\begin{equation}\label{bridgeC}
 \epsilon_s(K)=1
 \ \Longleftrightarrow\
 p_{\mathcal X_s}(K(C))=1
 \ \Longleftrightarrow\
 (\forall L/K)\ p_{\mathcal X_s}(L)=p_C(L).
\end{equation}
There is an $s_*$ with $U(s_*,1)$, since the list of machines
contains a machine printing $(0,1)$. Thus $p_{\mathcal X_{s_*}}=p_C$
on all extensions of $\Q$. On the other hand all $p_{\mathcal X_s}$
are bounded above by $p_C$ because of the first factor in
\eqref{family}. It is precisely this factor that makes the comparison
over arbitrary extensions go in both directions.

\section[Split rank and unordered lists]{Split rank and the unordered scheme}
\label{sec:rank}

We describe the passage from the affine family to powers. The
field-valued statement will be applied over fields that are not
algebraically closed. It is important to account for this even if
the geometric fibres are smooth and integral.

\subsection{Three versions of decomposition}

Let $V/k$ be finite-dimensional over a field of characteristic zero.
Use $\PP(V)$ for the space of lines in $V$. Its Veronese image
in $\PP(\Sym^d V)$ consists of the lines $k u^d$ after extension
to the field of definition of the point. Let $\mathcal P$ be the
affine cone on this image with the vertex removed. It is the
complement of the zero section in the total space of $\OO(-d)$
on $\PP(V)$. In particular a $k$-point of $\mathcal P$ is a nonzero
weighted power over $k$. Choosing a generator of a rational line
introduces a multiplier in $k^\times$ and requires no extraction
of a $d$th root.

For $H\in\Sym^d V$ and an integer $l>0$ take the addition fibre
\[
      \mathcal L_l(H)=
      \left\{(q_1,\ldots,q_l)\in\mathcal P^l:
                      \sum_{j=1}^l q_j=H\right\}.
\]
This is a scheme, with the fibre structure given by the addition
map. For ordinary tensor rank use the corresponding cone on the
Segre image of $\PP(V)^d$, again with the origin removed and with
the normalized polarization of $H$ as the target. In each case a
\emph{split list} over $L$ means an actual tuple of $L$-points of
the cone satisfying the sum. The adjective is used also when an
ordering is immaterial.

\begin{lem}\label{indep}
If $l$ is the minimum over a field $L$ for the chosen kind of
decomposition, the $l$ terms of every split list at this length are
linearly independent over $L$.
\end{lem}
\begin{proof}
Write a dependence $\sum b_j q_j=0$ with $b_i\ne0$. Subtract
$b_i^{-1}$ times the dependence from the sum for the tensor. The
coefficient of $q_i$ vanishes. Every nonzero scalar multiple of a
term is still a term in the weighted or ordinary convention, so the
remaining terms give a shorter decomposition.
\end{proof}

At the geometric minimum $l$ all ordered geometric lists therefore
have distinct directions. The symmetric group on $l$ letters acts
freely. The scheme of unordered lists is the quotient
\[
                         \mathcal M_l(H)=\mathcal L_l(H)/S_l
\]
for the weighted version. It exists as a scheme by the finite
group quotient construction for quasi-projective schemes. Over the
free locus the quotient map is a finite \'etale torsor
\cite{SGA,Stacks}. In particular the fibre above an $L$-point is
a finite \'etale $L$-scheme of orderings. Its being nonempty
geometrically is automatic. Existence of an $L$-point of that fibre
is a further condition.

\begin{ex}\label{ex:nonsplit}
Over $\Q$ consider the binary cubic
\[
 (x+\sqrt2 y)^3+(x-\sqrt2 y)^3=2x^3+12xy^2 .
\]
The two directions give a rational point of the unordered
length-two scheme. They are exchanged by conjugation. In fact the
form has no split length-two list over $\Q$. Its first derivatives
span the two-dimensional space generated by $x^2+2y^2$ and $xy$.
If it had a split list of length two this span would be generated
by two squares of rational linear forms. For such a square
$(a x+b y)^2$ in the span one must have $b^2=2a^2$. Thus no nonzero
such square exists. The derivative dimension proves that two is
the geometric minimum.
\end{ex}

\subsection{The result on pure-power families}

We use the following theorem in the one-parameter case. Its
assertions about existence of split lists and about the quotient are
both part of the input.

\begin{thm}[Ganz, {\cite[Theorem 1.3]{Waring}}]\label{gan}
Let $X\to\A^1_k$ be an affine scheme of finite type over a field
$k$ of characteristic zero, and $d\ge3$. There are a vector space
$V$, a form $P\in\Sym^d V$, vectors $v,v_0\in V$ and a positive
integer $N$ such that, with $H_z=P+z v^d$, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The geometric forms are concise and absolutely irreducible.
The relative unordered length-$N$ scheme is isomorphic, over
$\A^1_k$, to $X\times_k\mathcal R$ for a fixed smooth geometrically
integral rational variety $\mathcal R$ with a $k$-point. The
isomorphism commutes with base change.
\item For every field extension $L/k$ and $z\in L$, both the
weighted rank and the ordinary rank of the polarization over $L$
are $N$ if $X_z(L)\ne\varnothing$ and $N+1$ otherwise.
\item $H_z-v_0^d$ has a split length-$N$ expression over $L$ for
all such $z$.
\end{enumerate}
\end{thm}

Here is the precise distinction in our use of the three clauses.
Projection in (a) sends even a nonsplit unordered point to an
$X_z$-point. In the reverse direction (a) supplies an unordered
point. We use the existence assertion of (b) to obtain a split
list, which can be a different point of the unordered space.
Likewise, the implication from an ordinary length-$N$ list to a
point of $X_z$ is part of (b). It would not follow from a
description of the symmetric quotient alone. The assertion that the
two ranks are never larger than $N+1$ can alternatively be obtained
by adding back the one term in (c).

The distinction also matters when applying (b) over function fields
of parameter spaces. Theorem~\ref{gan} allows every extension
$L/k$. Later we will apply it at generic points over fields of
transcendence degree much larger than one. A theorem only over
number fields would not suffice for those steps.

\subsection{An exact transfer}

Apply Theorem~\ref{gan} with $k=\Q$ and $X=\mathcal X$ as in
\eqref{family}. In the curve case we get the following formula,
for every $s\in\N$ and $L/\Q$. We obtain
\begin{equation}\label{master}
 r_s(L)=N+1-p_C(L)\prod_{M\mid L\otimes T_s}p_Y(M).
\end{equation}
Here and below the notation under the product denotes the field
factors in \eqref{xpoint}. In particular the test involves every
factor. If $L$ happens to contain one embedding of $T_s$, an
$L$-point on $Y$ suffices for all the factors, but the mere existence
of a point over some proper extension factor would not suffice.

\begin{prop}\label{rankdetect}
For this pencil and $K\in\K$ we have
\begin{align}
 r_{s_*}(L)&=N+1-p_C(L) \qquad(L/\Q),\label{best}\\
 r_s(K(C))&=N+1-\epsilon_s(K),\label{masterK}\\
 \epsilon_s(K)=1&\quad\Longleftrightarrow\quad
              (\forall L/K)\ r_s(L)=r_{s_*}(L).
                                                        \label{alltest}
\end{align}
The entire relative unordered length-$N$ scheme is constant after
the degree-$100$ \'etale base change of Proposition~\ref{etale} over
$\Omega$. After that base change its fibre is
\[
              C^\circ\times(Y^\circ)^{25}\times\mathcal R .
\]
\end{prop}
\begin{proof}
Use \eqref{bridgeC}, with $K=\Q$ and $s=s_*$ first. This gives
\eqref{best} by \eqref{master}. For arbitrary $s,K$ the first
equivalence in \eqref{bridgeC} gives \eqref{masterK} and the second
gives \eqref{alltest}. The assertion for the scheme follows by
multiplying \eqref{constantX} by the fixed factor of
Theorem~\ref{gan}. Both operations commute with base change.
\end{proof}

The geometric minimum is $N$ since the product is nonempty over an
algebraically closed field. For any extension $L/\Q$ we also have
the exact equivalences
\begin{align*}
 r_s(L)=N
   &\quad\Longleftrightarrow\quad
       \mathcal M_N(H_s)(L)\ne\varnothing\\
   &\quad\Longleftrightarrow\quad
       \mathcal L_N(H_s)(L)\ne\varnothing.
\end{align*}
They concern existence. They do not identify the set of rational
points of the quotient with orbits of rational tuples. The first
equivalence uses the product and the existence of a rational point
of $\mathcal R$. The second uses the rank criterion just explained.
Example~\ref{ex:nonsplit} illustrates why this reasoning is specific
to the realization theorem.

\begin{cor}[Smooth projective models]\label{smoothmodels}
Let $Z_s$ be any smooth projective model of $\mathcal M_N(H_s)$.
For every $L/\Q$ one has
\[
                           p_{Z_s}(L)=[r_s(L)=N].
\]
\end{cor}
\begin{proof}
The proper smooth variety
\[
                   C\times\Res_{T_s/\Q}(Y_{T_s})
\]
has point predicate $p_{\mathcal X_s}$, by the field-factor
description and Lemma~\ref{affine}. Properness and smoothness follow
by splitting $T_s$ over a finite extension and using descent. It is
projective, for example by descending the product polarization from
the factors using the tensor product of the pullbacks of a common
very ample bundle \cite{BLR}. It is geometrically integral.

The affine bundle on $Y$ is trivial over a nonempty open.
Restricting scalars of this open gives a dense open of the
restriction of scalars, as can be checked over $\bQ$. On it
restriction of scalars of the trivial bundle is a trivial affine
bundle with fibre dimension multiplied by $25$. The analogous
statement for $C$ and rationality of $\mathcal R$ show that
$\mathcal M_N(H_s)$ is birational over $\Q$ to the displayed
proper variety times a projective space. Smooth projective models
exist by compactification and resolution in characteristic zero
\cite{Hironaka}. Apply Lemma~\ref{ln} in the two directions between
$Z_s$ and the product with projective space. Finally use
\eqref{master}.
\end{proof}

\section[Every completion]{Minimum rank over every completion}
\label{sec:places}

The local assertion uses two different sources of points. For
absolute values nontrivial on the constants the result follows
from comparison over extensions of completions of $\Q$. At a
geometric place, the residue field need not itself be a completion.
We first prove a general lemma taking care of both cases.

\begin{lem}\label{residue}
Let $F/\Q$ have finite positive transcendence degree $n$. Let $w$
be a nontrivial absolute value of $F$ trivial on $\Q$. It is
nonarchimedean and its residue field $\kappa$ contains $\Q$ with
\[
                         \trdeg_\Q\kappa\le n-1 .
\]
\end{lem}
\begin{proof}
The absolute values of positive integers are bounded. Applying
the binomial theorem to high powers of a sum and taking roots
gives the ultrametric inequality. Write $\mathfrak o_w$ for its
valuation ring and choose $0\ne t$ with $|t|_w<1$. Let
$\bar x_1,\ldots,\bar x_j$ be algebraically independent residues,
with lifts $x_1,\ldots,x_j\in\mathfrak o_w$.

In a purported polynomial relation involving $t$ and the $x_i$,
cancel the greatest common power of $t$. The remaining constant
term in $t$ is a nonzero polynomial in the $x_i$ with rational
coefficients. Its reduction cannot vanish by the independence
hypothesis. All positive powers of $t$ reduce to zero, a contradiction.
Thus $1+j\le n$. This proof does not require discrete value group.
\end{proof}

\begin{prop}[Local comparison]\label{everyplace}
Suppose $B,A$ as in \eqref{family} satisfy $\dim B=n\ge1$ and
$p_B=p_A$ on all fields over $\Q$ of transcendence degree less than
$n$ and on all extensions of completions of $\Q$. Let $K/\Q$ be
any algebraic extension and $F=K(B)$. Then for every $s\in\N$ and
every nontrivial absolute value $w$ of $F$,
\[
                        \mathcal X_s(F_w)\ne\varnothing .
\]
\end{prop}

\begin{proof}
The generic point gives a $B$-point over $F_w$. If the restriction
to $\Q$ is nontrivial then the inclusion of $\Q$ extends to an
embedding of its completion into $F_w$ for the induced topology.
By Ostrowski's theorem the completion is $\mathbb R$ or some
$\Q_p$ \cite{Neukirch}. Each finite field factor of $F_w\otimes T_s$
is an extension of that completion. The claim follows by
\eqref{xpoint}.

In the other case $\trdeg_\Q F=n$. By Lemma~\ref{residue} its
residue field has transcendence degree less than $n$. Let $M$ be
any field factor of $F_w\otimes T_s$. A finite extension of a
complete nonarchimedean field, with its extending absolute value,
is complete and has finite residue extension
\cite{EP}. Completion of $F$ itself did not change its residue
field, by density. Thus $\kappa_M$ still has transcendence degree
less than $n$.

Properness gives a $B$-point over $\kappa_M$ by specializing the
$M$-point. By the hypothesis there is an $A$-point over $\kappa_M$.
Here all nonzero rational numbers are units of the valuation ring.
The base change of $A/\Q$ to that ring is smooth. The ring is
henselian by completeness for its real-valued absolute value.
The smooth lifting property for henselian local rings
\cite{BLR,Stacks} therefore gives an $A$-point over the valuation
ring and then over $M$. One can prove the lifting assertion by
choosing an \'etale chart at the residue point, lifting the affine
coordinates arbitrarily and applying the henselian property to
the resulting \'etale fibre. This argument applies to each factor.
Equation~\eqref{xpoint} finishes the proof.
\end{proof}

\subsection{Consequences for the curve}

For $B=C$ the hypothesis of Proposition~\ref{everyplace} is
Theorem~\ref{li}(a). Thus the rank in every such completion of
$K(C)$ is $N$ for any algebraic extension $K$ of the constants.
The additional degree restriction defining $\K$ is needed for
decoding the global rank, not for this local assertion.

\begin{cor}\label{localfail}
For $K\in\K$ and every $s$ with $\epsilon_s(K)=0$, the smooth
geometrically integral variety $\mathcal M_N(H_s)$ has no
$K(C)$-point but has a point over every nontrivial absolute-value
completion of $K(C)$. The same assertion holds for every smooth
projective model. Over the completions one can take actual split
lists of length $N$.
\end{cor}
\begin{proof}
Combine Proposition~\ref{rankdetect},
Corollary~\ref{smoothmodels} and Proposition~\ref{everyplace}.
\end{proof}

For a curve one can also see the geometric-place argument directly.
A nontrivial valuation trivial on the constants has centre a closed
point on the proper curve, since a valuation ring containing the
function field is the trivial one. The local ring there is a discrete
valuation ring dominated by the given ring. These two valuation
rings must agree, as inverting a uniformizer would yield the field.
The residue field is algebraic over $\Q$. The lift through the
smooth model of $Y$ over the valuation ring works even if the
particular map $Y\to C$ has a singular fibre above the closed point.
Only existence of some point of $Y$ is used.

In particular these examples differ from a failure to glue
compatible orderings of a single configuration. There is no global
point even after forgetting the order, and no global point on
the smooth projective models. The local points can be represented
by summands over the completion itself.

\section[The fixed-field decision problem]{The fixed-field decision problem}
\label{sec:constants}

\subsection{Proof of the first two theorems}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $C$ as in Section 3 and $X=\mathcal X$ as in
\eqref{family} with $B=C$, $A=Y$. The curve is fixed by choices
prior to the application of Theorem~\ref{gan}. Those choices are
independent of $d$. Theorem~\ref{gan} and
Proposition~\ref{rankdetect} prove (i) and (ii), except for
nonvanishing of the pencil direction which will follow below.

Since $S(\Q)=\{1\}$, formula \eqref{masterK} gives
\begin{equation}\label{ground}
                       r_s(\Q(C))=N
                      \quad\Longleftrightarrow\quad U(s,1).
\end{equation}
Let $I\subseteq\N$ be any \ce{} set. Choose a machine $e$ that
prints exactly the pairs $(i,1)$ with $i\in I$. Closing the outputs
under \eqref{adm} does not add any first-column entries. Thus
\[
       i\in I\quad\Longleftrightarrow\quad
       r_{2^{e+1}i+2^e-1}(\Q(C))=N .
\]
The set in \eqref{ground} is \ce{} by construction. Taking $I$
to be the halting set proves completeness and undecidability
\cite{Turing,Rogers,Soare}. There is both a successful and a failed
parameter, so $v\ne0$ in the expression for $H_s$.

Proposition~\ref{everyplace} proves the assertion on completions.
The final equality on low-dimensional and local extensions follows
from Theorem~\ref{li}(a) and Proposition~\ref{affinedetect},
since both classes are stable under finite extensions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{table}]
For every $a\in\D$ we have $S(K_a)=\{1,a\}$, as a set with one
element when $a=1$. Indeed, if $(x+y\sqrt a)^2$ is rational for
$a\ne1$ then $xy=0$. The condition that $D_s$ meet $S(K_a)$ is
therefore equivalent to $U(s,a)$ by \eqref{adm}. This is the only
place where the closure of the enumeration is needed to read a
single quadratic column. By \eqref{best} and \eqref{alltest} the
reference rank is minimal and \eqref{eq:all} follows. Choose a
machine $e$ for $R$. With $b=2^{e+1}$, $c=2^e-1$, use
\eqref{univ} and \eqref{masterK} to obtain \eqref{tableformula}.
The full table equals $U$, which is \ce{} and admissible.
\end{proof}

The computability statements are existence results for fixed
objects. Choosing a good index $\sigma$ of the geometric family in
Section 3 uses avoidance of finitely many indices. There is no need
to find them uniformly from an arbitrary input machine. The machine
index in the last two proofs changes $s$ and leaves $\sigma$ fixed.
In particular no appeal is made to effective resolution of
singularities or a uniform procedure to compute the integer $N$
from a list.

\subsection{Direct enumerability over the function field}

The reduction proves more than the existence of enumerable
solutions to one decision problem. We detail the computational
presentation of the test field to separate the role of the field
from the use of the index $\sigma$.

\begin{lem}\label{present}
Let $k$ be a countable field with an effective presentation, possibly
relative to an oracle. If $B/k$ is a fixed geometrically integral
variety given by equations on a nonempty affine open, the field
$k(B)$ admits an effective presentation relative to the same oracle.
Both the existence of a split length-at-most-$l$ decomposition and
the existence of a solution of a finite system of polynomial
equations over $k(B)$ are enumerable in this presentation.
\end{lem}
\begin{proof}
Use the coordinate ring of an affine open. Polynomial ideal
membership over a computable field is decidable by a Gr\"obner
basis computation \cite{CLO}. Thus equality of residues modulo the
defining ideal is decidable. That ideal is prime. Enumerate pairs
of polynomial residues with nonzero denominator. Test equality by
cross multiplication. A canonical representative can be obtained
by taking the first equivalent code in a fixed enumeration, which
requires a finite search bounded by the initial code. The field
operations are then effective. The argument relativizes since every
step uses just finitely many field operations and equality tests.

Enumerating tuples gives the second assertion for polynomial
systems. For the decomposition condition, include the coefficients
and vector coordinates among the unknowns. In the weighted case
compare coefficients of the resulting polynomial. In the ordinary
case compare tensor entries. Zero terms are allowed for the
at-most question. Nonvanishing, if required, can be expressed by
an auxiliary inverse after choosing one nonzero coordinate.
\end{proof}

Taking $k=\Q$ shows directly that the rank-$N$ language belongs
to the \ce{} sets, since $N$ is a lower bound. More generally
Theorem~\ref{main} implies the following restriction on
Diophantine decision.

\begin{cor}\label{fixedsystem}
There is a fixed finite system of polynomial equations over $\Q$
in a parameter and a fixed tuple of variables with these properties.
At $s\in\N$ it is soluble over every nontrivial absolute-value
completion of $\Q(C)$. Existence of a solution in $\Q(C)$ is
\ce{}-complete as a function of $s$. Only one equation needs to
contain $s$, and it can occur as an additive constant.
\end{cor}
\begin{proof}
Use the coefficient equations for the weighted length-at-most-$N$
problem in the basis starting with $v$. The monomial dual to $v^d$
has coefficient $P_0+s$. Theorem~\ref{main} applies term by term.
\end{proof}

\subsection{The precise dependence on algebraic constants}

For algebraic extensions outside the range of \eqref{masterK}
we do not assert that the rational square classes suffice.
Within that range they give a complete description. For example,
let $K$ be any algebraic extension all of whose finite subextensions
have degrees prime to $30$. It has no quadratic subfield and no
new rank-$N$ parameters in comparison with $\Q$. The family thus
works unchanged over $K(C)$ even if there is no effective description
of $K$.

For multiquadratic fields there is a useful explicit form. Fix the
odd primes $p_0,p_1,\ldots$ in increasing order and put
\begin{equation}\label{constS}
     k_S=\Q(\sqrt{p_j}:j\in S),\qquad
     a_I=\prod_{j\in I}p_j\quad(I\subset\N\text{ finite}).
\end{equation}
The empty product is $1$. We use no distinguished square root
common to all the fields. In particular $k_\varnothing=\Q$.
The square classes are
\begin{equation}\label{kummer2}
                 S(k_S)=\{a_I:I\subseteq S,\ I\text{ finite}\}.
\end{equation}
To see this, first restrict to finite $S$. The prime classes are
independent in $\Q^\times/\Q^{\times2}$ by unique factorization.
The simultaneous sign changes give a Galois group
$\{\pm1\}^S$, since otherwise a product of distinct radicals would
be rational. An element whose square is rational lies in a single
character line, as in Lemma~\ref{kummer}. This proves
\eqref{kummer2} for finite $S$, and the general case follows by
descent to a finite subset.

For a sequence $(\mathcal I_i)$ of collections of finite subsets of
$\N$, say that it is uniformly \ce{} if the pairs $(i,I)$ with
$I\in\mathcal I_i$ form a \ce{} relation. The following is a
simultaneous version of the multiquadratic principle of
\cite[Corollary 9.1]{Li}. All the rows use one pencil and one
curve.

\begin{thm}[Finite evidence]\label{finite}
As $i$ varies, let $\mathcal I_i$ be any uniformly \ce{} sequence
of collections of finite sets. There are $b>0$ and $c\ge0$ such that
for all $i\in\N$ and \emph{all} $S\subseteq\N$,
\begin{equation}\label{open}
 r_{bi+c}(k_S(C))=N\quad\Longleftrightarrow\quad
                  \exists I\in\mathcal I_i\quad I\subseteq S .
\end{equation}
Conversely the rank-$N$ predicate on the entire pencil over these
fields has this form, uniformly in the parameter. The same
equivalences hold for agreement with the reference over all
extensions of the constant field $k_S$.
\end{thm}
\begin{proof}
Choose a machine that prints $(i,a_I)$ for every $I\in\mathcal I_i$.
An empty $I$ makes the rank test succeed for every $S$, exactly as
does closure of the corresponding row under \eqref{adm}. In its
absence no closure step changes the row. Use \eqref{kummer2} and
\eqref{masterK} on the progression for the chosen machine.

For the converse list $(s,I)$ whenever $(s,a_I)$ occurs in $U$.
This can be done by dovetailing over finite sets $I$, since the
product $a_I$ is computable. Equation~\eqref{kummer2} proves that
the resulting list works. Finally use \eqref{alltest}.
\end{proof}

\begin{ex}
Let the desired condition be that either $0,3\in S$ or some pair of
consecutive integers belongs to $S$. Use the single output class
$p_0p_3$ and the classes $p_jp_{j+1}$ for $j\in\N$. A root of
$Z^2-p_jp_{j+1}$ in $k_S$ means both square roots have been adjoined.
This assertion is special to the family \eqref{constS}. A general
quadratic field can contain a square root of a product without
containing either factor's square root.
\end{ex}

\section[Oracle fields]{One pencil realizing the Turing jump}
\label{sec:jump}

The family of all subsets $S$ used in \eqref{constS} has an order
obstruction. Adding radicals can only make new decompositions
possible. To express an oracle computation using negative as well as
positive answers, choose a collection of incomparable constant
fields.

\subsection{Signed finite evidence}

For $X\subseteq\N$ denote its characteristic function by $\chi_X$.
Choose one prime per pair by setting
\begin{equation}\label{signedfield}
        S_X=\{2j+\chi_X(j):j\in\N\},\qquad
        L_X=k_{S_X},\qquad F_X=L_X(C).
\end{equation}
If two such sets differ, each contains an element outside the other.
Formula \eqref{kummer2} shows that neither constant field includes
the other. The fields are totally real algebraic extensions of $\Q$.
All the finite stages have degree a power of two.

For a finite partial binary function $\theta$ let
\[
                 I_\theta=\{2j+\theta(j):j\in\dom\theta\}.
\]
Here $\dom\theta$ is the finite set of arguments where $\theta$ is
specified. Then $I_\theta\subseteq S_X$ if and only if $X$ agrees
with $\theta$ on its domain. For a given $\theta$ this defines a
clopen cylinder in Cantor space $2^\N$. Recall that an effectively
open subset of Cantor space is a computably enumerable union of
such cylinders \cite{Nies}.

\begin{thm}[Uniform relative enumeration]\label{rel}
Suppose $V(i,X)$ is a predicate, uniformly computably enumerable
relative to $X$. Thus a single oracle machine on input $i$ halts
with oracle $X$ exactly when $V(i,X)$ holds. Then there exist
integers $b>0,c\ge0$, independent of $X$, with
\[
            V(i,X)\quad\Longleftrightarrow\quad
            r_{bi+c}(F_X)=N .
\]
Conversely the language of minimum ranks on this pencil is uniformly
computably enumerable relative to $X$.
\end{thm}

\begin{proof}
Enumerate $i$, a finite partial assignment $\theta$ and a time
bound $h$. Run the oracle machine with this assignment for at most
$h$ steps, abandoning that trial at the first query outside
$\dom\theta$. If the machine halts, put $I_\theta$ into
$\mathcal I_i$. Every successful finite run is valid for every
oracle extending $\theta$. Every halting computation uses just
finitely many queries and appears in the enumeration with the
assignment given by the oracle on those queries.
Theorem~\ref{finite} now gives the asserted affine substitution.

Conversely, for a given $s$ enumerate the finite sets in the
converse of Theorem~\ref{finite}. Membership in $S_X$ costs one
oracle query per integer, so existence of a finite set contained
in $S_X$ is computably enumerable relative to $X$.
\end{proof}

The proof gives an exact topological description as well. The sets
\[
                      \{X:r_s(F_X)=N\},\qquad s\in\N ,
\]
range over all effectively open subsets of Cantor space. Entire
uniformly effective sequences of opens occur on individual
arithmetic progressions. In this assertion the topology concerns
the choice of the constant field. It is unrelated to the topology
of a completion of the function field.

\subsection{Degrees and field presentations}

Let $X'$ denote the halting set for oracle programs with oracle
$X$, using diagonal inputs. The definition is insensitive up to
computable many-one equivalence to using arbitrary program-input
pairs, by the usual parameter theorem \cite{Rogers,Soare}.

\begin{cor}[Exact jump]\label{jump}
There is a computable affine map $i\mapsto bi+c$ with $b>0$ such
that, for every $X\subseteq\N$,
\[
                i\in X'\quad\Longleftrightarrow\quad
                           r_{bi+c}(F_X)=N .
\]
The rank-$N$ set on all of $\N$ is many-one equivalent to $X'$,
with computable reductions uniform in $X$. Its characteristic
function and the two numerical rank functions have Turing degree
$\deg_T(X')$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{rel} to the halting predicate. In the other
direction use a single oracle program for the converse of that
theorem and insert $s$ as a constant in the program, ignoring its
ordinary input. Its index is computable from $s$ with no oracle
access. Membership of this index in $X'$ gives the converse
reduction. The two possible ranks are fixed consecutive integers,
so the numerical assertion follows.
\end{proof}

\begin{prop}[Information in the ground field]\label{presentation}
The field $F_X$ has a presentation computable relative to $X$.
In every presentation of $F_X$ as a countable field with effective
access to equality and field operations, the information in that
presentation suffices to compute $X$.
\end{prop}
\begin{proof}
For the first statement write each element of a finite stage of
$L_X$ in the basis of distinct products of the chosen square roots.
These basis elements are independent by \eqref{kummer2} and its
proof. Arithmetic in this basis reduces to arithmetic on rationals,
with inversion by linear equations. Pass to common finite stages
by inserting zero coefficients. The list of generating primes in
each initial stage is computable in $X$. This presents $L_X$,
and Lemma~\ref{present} applies to the fixed curve.

Conversely, for each $j$, search the presentation simultaneously for
a root of each of
\[
                    z^2=p_{2j},\qquad z^2=p_{2j+1}.
\]
The constants $L_X$ are algebraically closed in $F_X$ by geometric
integrality of $C$. Precisely one search succeeds, by
\eqref{kummer2}. It gives $\chi_X(j)$. The search uses only the
field operations and the distinguished prime subfield.
\end{proof}

For the presentation in the first part the rank question is
strictly harder in Turing degree than the field operations, by
the jump theorem. There is no conflict with enumerating decompositions.
That search uses the operations and halts only on the positive
instances. The integer $i$ of Corollary~\ref{jump} occurs in the
polynomial over $\Q$. No oracle-dependent element of $F_X$ is
needed in constructing the polynomial.

\begin{cor}\label{manyfields}
As $X$ varies there are continuum many distinct Turing degrees of
rank sequences for this single pencil. Each of these sequences gives
identically the smaller rank after passage to any nontrivial
absolute-value completion of its field.
\end{cor}
\begin{proof}
Every $X$ is computable in $X'$ by a machine that halts according to a
single oracle answer. For a fixed degree there are only countably
many subsets of $\N$ computable in a representative. Thus each
fibre of $X\mapsto\deg_T(X')$ is countable, proving the cardinality
claim. Apply Proposition~\ref{everyplace} for the local assertion.
\end{proof}

\subsection{Comparing profiles of a pair of forms}

For $s\in\N$ write
\[
       Q_s=\{a\in\D:r_s(K_a(C))=N\}.
\]
By Theorem~\ref{table}, $Q_s$ is the set of constants where agreement
with the reference holds over every extension. In particular, even
though this last description uses a universal quantifier over
fields, $Q_s$ is uniformly enumerable.

\begin{thm}\label{profiles}
Each of the following relations on pairs $(s,t)$ is
$\Pi^0_2$-complete under many-one reductions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Q_s\subseteq Q_t$,
\item $Q_s=Q_t$,
\item for all $K\in\K$, $r_t(K(C))\le r_s(K(C))$,
\item for all $K\in\K$, $r_t(K(C))=r_s(K(C))$.
\end{enumerate}
One may use only multiquadratic $K$ in the last two conditions.
\end{thm}

\begin{proof}
We have $Q_s=D_s$. Formula \eqref{masterK} shows that inclusion
implies (c), and testing just $K_a$ yields the converse. Equality
is two inclusions. Since the sets $D_s$ are uniformly enumerable,
inclusion says that for every finite stage of the first enumeration
there exists a stage of the second containing the first finite
output. This gives the $\Pi^0_2$ upper bound.

For hardness let $J$ be given by
\[
             j\in J\quad\Longleftrightarrow\quad
                   (\forall k)(\exists l)\,P(j,k,l)
\]
for a decidable predicate $P$. Use one fixed machine listing
$(j,p_k)$ whenever $P(j,k,l)$ is seen for some $l$. It has no
output in column $1$. Another machine prints every $(0,p_k)$
and nothing else. Its parameter $s$ is fixed, and the first machine
gives $t=\lambda(e,j)$ varying affinely with $j$. Now $Q_t\subseteq Q_s$
always, with equality exactly on $J$. This also gives the hardness
of $Q_s\subseteq Q_t$.
\end{proof}

The comparison in this theorem ranges over the presented test
fields $K(C)$. It does not equate agreement of two arbitrary
profiles there with agreement on every extension field. The latter
assertion was proved for comparison with $H_{s_*}$ in
\eqref{alltest}, using the specific point predicate of the reference.

\section[Degree of a decomposition]{Degree of a decomposition over the curve}
\label{sec:cost}

The undecidability statement measures the difficulty of determining
whether a split minimum list exists. It need not by itself imply
a useful lower bound on the degrees of the rational functions
required to write one. Even if one bounded all degrees by a
constant, the coefficients would range over a number field with
no bound on their heights. This section relates the minimum
geometric cost of a list to an independent geometric problem.

\subsection{Directions and costs}

Let $K\in\K$ and $F=K(C)$. A point of $\PP^r(F)$ gives a morphism
$f:C_K\to\PP^r_K$ by properness. Put
\[
        \degp(f)=\deg f^*\OO_{\PP^r}(1).
\]
This is the degree of a line bundle on the curve. If the morphism
is constant the degree is zero. It is unchanged by extending
the field of constants. No embedding of $K$ into a local field is
used to measure this cost.

For a split weighted list we take the maximum of the projective
degrees of its $N$ directions $[u_j]$. For an ordinary tensor list we
use the maximum over all $dN$ directions $[u_{ji}]$. The directions
of a nonzero simple tensor are well defined, for instance by the
images of its one-slot flattenings. The multipliers are not charged.
If $\epsilon_s(K)=1$ let
\[
        h_{\ww}(s;K),\qquad h_{\ttn}(s;K)
\]
be the least such costs among rank-$N$ split lists. Both exist as
nonnegative integers by \eqref{masterK}. Polarizing a weighted list
without changing its directions gives
\begin{equation}\label{costorder}
                       h_{\ttn}(s;K)\le h_{\ww}(s;K).
\end{equation}

Fix once and for all a projective embedding of $Y$ over $\Q$.
For $E=E_s(K)$ write $m(s;K)$ for the minimum of $\degp(f)$ over
all morphisms
\[
                   f:C_E\longrightarrow Y_E ,
\]
where degree is measured after this embedding. By
Lemma~\ref{sect} the set is nonempty on precisely the same
parameters. Every such morphism becomes a section after
precomposition with an automorphism of the source. This preserves
$\degp$, so the minimum is unchanged if restricted to sections.

\begin{thm}[Uniform comparison of costs]\label{comparison}
There is a constant $A\ge1$, depending on the fixed construction
and the degree $d$, such that whenever $K\in\K$ and $\epsilon_s(K)=1$,
\[
 \frac{1+m(s;K)}{A}
 \ \le\ 1+h_{\ttn}(s;K)
 \ \le\ 1+h_{\ww}(s;K)
 \ \le\ A(1+m(s;K)).
\]
\end{thm}

We give details because a nonuniform rational parametrization of
the lifts at each $s$ would not suffice.

\subsection{Bounded formulas on strata}

\begin{lem}[Piecewise sections]\label{spread}
Let $D\to S$ be of finite type over $\Q$ and let $Z\to S$ be
another finite type morphism, with $D,S,Z$ of finite type over
$\Q$. Suppose for every extension $L/\Q$ and every $d\in D(L)$
there is a $Z(L)$-point over its image in $S(L)$. Then $D_{\rm red}$
is a finite disjoint union of locally closed reduced subschemes
$D_i$ each admitting an $S$-morphism $D_i\to Z$.
\end{lem}
\begin{proof}
For each irreducible component with its reduced structure, apply
the assumption to its generic point over its own function field.
The point of $Z$ above it extends to a morphism on a dense open
subset of the component. Indeed restrict to affine charts meeting
the image, clear the finitely many denominators and impose the
equations for the morphism to $S$ on the same open. We may shrink
to avoid all other components. The chosen opens are disjoint and
their complement has smaller dimension. Induction proves the
assertion. Passing to reduced structures does not change which
field-valued points have been covered.
\end{proof}

\begin{lem}[Projective degree bound]\label{bounded}
Let the inputs of a finite list of rational formulas consist of
constants and coordinates on a fixed product of projective spaces.
The formulas give points of a fixed projective space on the charts
where the indicated denominators and the required projective
coordinates are nonzero. Allow a finite choice of input and output
charts. Suppose the inputs over a curve function field have
projective degrees at most $H$. Then all defined outputs have
projective degree at most $aH$ for a fixed $a$ independent of
the constants. The same assertion holds after an algebraic extension
of the constant field.
\end{lem}

\begin{proof}
For each input point choose a nonzero homogeneous coordinate giving
a chart. Its pullback has a zero divisor of degree at most $H$.
The pole divisors of all ratios to that coordinate are bounded by
this divisor. Sum the divisors for the finitely many inputs, obtaining
$D$ with $\deg D\le tH$ for $t$ inputs. A polynomial of total degree
at most $b$ in the ratios has pole divisor at most $bD$. The pole
degree of a quotient of two such polynomials, with denominator
nonzero, is at most $2b\deg D$ because a nonzero function has zero
and pole divisors of equal degree. The constants cost nothing.

Represent the output by $[1:g_1:\cdots:g_l]$. Its degree is bounded
by the sum of the pole degrees of the $g_i$. In fact put
$D'=\sum_i(g_i)_\infty$, omitting identically zero functions.
These coordinates are sections of $\OO(D')$. Removing their
common base divisor yields the morphism of degree at most $\deg D'$.
The bound follows by taking a maximum over the finite list.
All statements are preserved by base extension. These are elementary
divisor estimates as in \cite[Chapter IV]{Hartshorne}.
\end{proof}

If the inputs include affine coordinates given as rational functions,
the same proof uses their pole divisors. A morphism from an arbitrary
locally closed piece in a product of projective and affine spaces
to projective space has a finite chart description of this type.
Cover the inverse images of the target affine charts by affine opens
in the domain and then by principal opens in ambient affine charts
intersected with closed subschemes. Quasi-compactness gives a finite
list. A point over a field lands in some such chart even if its
image lies on the boundary of the first chart chosen.

\subsection{From directions to a section}

Consider the product of $N$ copies of $\PP(V)^d$ over $\Omega$.
In the fibre at $z$ take those tuples of ordinary directions whose
Segre images are independent and whose span contains the
polarization of $H_z$. This is a locally closed condition, by
requiring column rank $N$ on the Segre coordinates and vanishing
of the $(N+1)$-minors after appending the prescribed tensor.
Write $D_{\ttn}$ for the resulting reduced subscheme. Define
$D_{\ww}$ in the same way with $N$ copies of $\PP(V)$ and
Veronese coordinates.

For any extension field the directions from a length-$N$ list
give a point of the corresponding $D$ by Lemma~\ref{indep}. Conversely
choose rational representatives for such directions over their
field of definition. Independence gives a unique tuple of scalar
coefficients by linear algebra. None can vanish since the lower
bound of Theorem~\ref{gan} is $N$. Thus a field-valued point of
either $D$ gives a point of $\mathcal X$ over $z$ by
Theorem~\ref{gan}(b). The conclusion applies to generic points
too. In particular, Lemma~\ref{spread} gives finitely many morphisms
on strata from $D_{\ttn}$ to $\mathcal X$ over $\Omega$.

There is an evaluation morphism
\[
 \mathcal X\times_\Omega\Spec\mathcal T
                  \longrightarrow Y^\circ\times_\Q\Spec\mathcal T
\]
obtained from the restriction of scalars in \eqref{family}. On
coordinate rings it substitutes the two universal roots in the
twenty-five coefficient coordinates. Follow it by projection
to $Y$ and the fixed embedding. On each base-changed stratum of
$D_{\ttn}$ this is a morphism with a finite chart description.

Specialize at $z=s$ and take the $K(C)$-point coming from a list.
After adjoining $\alpha_s,\beta_s$ we get an $E(C)$-point of
$Y$ by Corollary~\ref{constantfield}. The two roots and $s$ are
constants on the curve. Lemma~\ref{bounded} therefore bounds
the degree of the resulting morphism to $Y_E$ by $a h_{\ttn}(s;K)$
when we start with an optimal-cost list. This proves the left
inequality in Theorem~\ref{comparison} after enlarging the constant.

\subsection{From a section to directions}

For the reverse estimate a descent of coordinate functions from
$E(C)$ to $K(C)$ is required. The degree of the constant extension
is bounded, but the arithmetic heights of its defining equations
are unbounded.

\begin{lem}\label{coeff}
If $f\in E(C)$ has pole degree at most $H$, write
\[
                  f=\sum_{0\le i,j<5} f_{ij}\alpha_s^i\beta_s^j ,
                  \qquad f_{ij}\in K(C).
\]
Every $f_{ij}$ has pole degree at most $25H$.
\end{lem}
\begin{proof}
Pass to an algebraic closure of $K$. There are $25$ embeddings
of $E$ over $K$. Apply them to the equality. The matrix of values
of the basis elements under these embeddings is invertible since
the extension is separable. In the present basis it is also a
tensor product of two Vandermonde matrices up to row order.
Each $f_{ij}$ is therefore a constant linear combination of
the $25$ conjugates of $f$. Their pole divisors have the same
degree and their sum bounds the pole divisor of the combination.
\end{proof}

Take a map of degree $m(s;K)$ from $C_E$ to $Y_E$. At the generic
point choose a projective coordinate of its image which is nonzero
and take the coordinate hyperplane defined by its vanishing. This
gives an $E(C)$-point of $Y^\circ$. In any fixed affine embedding
of $Y^\circ$ the coordinate functions of this point have pole
degrees at most $a_1 m(s;K)$ by Lemma~\ref{bounded}. There are only
finitely many choices of the coordinate hyperplane. For $C^\circ$
use the generic point of $C$ and a fixed hyperplane missing it.
This costs a constant independent of $s$ and $K$.

Using the presentation in Proposition~\ref{etale} and
Lemma~\ref{coeff}, we get a $K(C)$-point of $\mathcal X_s$ with all
affine coordinate pole degrees bounded by $a_2(1+m(s;K))$.
Now Theorem~\ref{gan}(b) gives, over every field, weighted directions
over each $\mathcal X$-point. Apply Lemma~\ref{spread} this time
from $\mathcal X$ to $D_{\ww}$ over $\Omega$. The finite choice of
formulas and Lemma~\ref{bounded} give weighted directions of cost
at most $a_3(1+m(s;K))$. Together with \eqref{costorder} this
proves Theorem~\ref{comparison}.

\begin{rem}
Neither inequality of Theorem~\ref{comparison} requires
a parametrization of all lifts by one rational formula. In
particular no rational choice of an ordering on the universal
unordered scheme is required. In the reverse direction the new
directions need only lie above the same parameter, not above the
particular $\mathcal X$-point used to obtain them.
\end{rem}

\section[The stage of a section]{Reading an enumeration stage from a section}
\label{sec:read}

In this section we use the construction underlying
Theorem~\ref{li}, with $m=12$. Only this section and its
quantitative consequences need the additional inputs from that
construction. Point existence alone would not imply a bound on the
time at which the list has a successful row.

\subsection{The elliptic coordinate}

For clarity we record what is used from Li's argument and how the
index of the enumeration enters it. We keep the letter $\sigma$
for the fixed parameter of his family. The variables $s,h$ below
come from our row \eqref{list}. Let $E$ be a number field with
$3\nmid[E:\Q]$.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item In \cite[Lemma 5.1 and Section 5.1]{Li} there is a fixed
elliptic curve $D/\Q$ and a fixed list of maps
$\psi_1,\ldots,\psi_b:C\to D$ such that every morphism $C_E\to D_E$
has a unique expression
\begin{equation}\label{elliptic}
                  P_0+\sum_{\nu=1}^b[z_\nu]\psi_\nu ,
                \quad z\in\Z^b,\quad P_0\in D(E).
\end{equation}
The integer coordinates encode the unknowns of one finite system.
The same independence modulo translations holds after extension
to $\C$, by the field quantifier in that lemma.
\item Li uses a finite family of marked closed points and a vector
in $\Z^b$ assigned to each mark. The coordinates of the integer
system and the arguments of the root tests are read as affine
integral forms in $z$. This includes the row variables.
Indeed \cite[Lemma 3.2]{Li} treats the relation consisting of
an enumeration index together with a tuple in that list, using
existential integer variables. The specified root conditions are
then imposed on that tuple in \cite[Section 5.1]{Li}. One can
retain every row variable by adjoining an equal copy to the
system of affine equalities.
\item There is a morphism $\rho_D:Y\to D$ from the $G$-coordinate
of \cite[Proposition 7.1]{Li}, where $G=D\times\PP^1\times\PP^9$.
For a section of $\pi_E$ the projection to $C_E$ is already
normalized in the sense of that proposition. At the generic point
the possibilities for another coordinate $\eta$ are $0,1,3$.
The first two would give a point of $R$ or $P_*$ respectively
over $E(C)$ in Li's notation. Neither is possible by
\cite[Lemma 4.3]{Li}. That lemma excludes a point of $R$ even over
$E(C\times P_*)$ and a point of $P_*$ even over $E(C\times R)$.
Hence $\eta=3$. The $G$-coordinate is an $E(C)$-point of the
projective hypersurface of \cite[Proposition 6.1]{Li}.
\end{enumerate}

The letter $D$ here denotes the elliptic curve only in this section.
It has no connection with the ring of the open parameter line.
The auxiliary varieties $R$ and $P_*$ in item (3) are fixed on
choosing the dimension in Li's construction.

\begin{lem}[Stage readout]\label{read}
There is a fixed affine integral form $\ell:\Z^b\to\Z$ such that
every section over $C_E$ yields an expression \eqref{elliptic}
for its elliptic coordinate with the following property. There
is a row $(u_t,w_t,a,h)\in\mathcal W$ passing in $E$ with
$h=\ell(z)$.
\end{lem}

\begin{proof}
Apply the necessity part of \cite[Proposition 6.1,
Sections 6.1--6.2]{Li} to the point in item (3), taking $L=M=E$
in his (5.3). We give the reading argument explicitly, since it is
the distinction between a bound for some solution and a bound for
the given section.

The necessity calculation, using the local conditions at the
marks in \cite[equations (6.1)--(6.4)]{Li}, forces the elliptic
coordinate $Z$ of that point to specialize to the origin at every
mark. It also forces the homogenized equations assigned to those
marks. Each $\psi_\nu$ takes the origin there. Consequently the
translation $P_0$ in \eqref{elliptic} is zero. At a mark with
assigned vector $v_j$ the local parameter $\tau_j$ on $C$ and
parameter $r_D$ at the elliptic origin satisfy
\[
          r_D(\psi_\nu)\equiv(v_j)_\nu\tau_j
                                      \pmod{\tau_j^2}.
\]
The linear term of the elliptic formal group law is addition
\cite[Chapter IV]{Silverman}. Thus the first-order reading of $Z$
is $\sum_\nu (v_j)_\nu z_\nu$. Constants in affine forms are
added in the equations at the marks.

In particular every reading is finite. The leading coefficient in
each root variable is one, so its homogenized equation does not
allow the point at infinity in that variable after the reading
has become finite. The replicated tests in
\cite[Lemma 4.2 and Section 6.2]{Li} consequently yield roots in
$E$ itself. The affine equality at the enumeration index forces
the index $\sigma$. The integral tests of \cite[Lemma 3.2]{Li}
give membership in that particular list for the row read from
the same $z$. Its last entry is the affine reading of the fourth
root parameter in \eqref{tests}, giving the fixed form $\ell$.
This uses the necessity calculation for the given point rather
than applying the existence equivalence to obtain an unrelated
point.
\end{proof}

The root of the linear equation at the last test is unimportant.
It is membership of the entire integer tuple in $\mathcal W$
that forces the stage to be genuine. Replacing $\mathcal W$ by the
projection to its first three coordinates would lose precisely this
information.

\subsection{Degree as a positive definite form}

Fix the divisor of the origin on $D$. For an arbitrary morphism
$f:C_\C\to D_\C$ write $\delta(f)$ for the degree of its pullback.
For constant maps we mean the degree of the pullback line bundle,
which is zero even at the origin.

\begin{lem}\label{positive}
There is $\lambda_0>0$ such that for all $z\in\Z^b$ and all
translations $P_0$,
\[
           \delta\left(P_0+\sum_{\nu=1}^b[z_\nu]\psi_\nu\right)
                \ \ge\ \lambda_0\sum_{\nu=1}^b z_\nu^2 .
\]
\end{lem}
\begin{proof}
Embed the constant field in $\C$ and choose an invariant
holomorphic differential $\omega$ on the elliptic curve, scaled so
that the integral of $(\sqrt{-1}/2)\omega\wedge\overline\omega$
is one. For a nonconstant map of compact smooth curves the integral
of the pullback of this area form equals its degree. This follows
by integrating over the complement of the finitely many branch
values \cite{Forster}. For a constant map both sides vanish.

By translation invariance the pullback differential for the map in
the statement is $\sum z_\nu\psi_\nu^*\omega$. Its squared norm on
the curve is a nonnegative real quadratic form in $z$ with values
in $\Z$ at all integral vectors. The matrix is rational by evaluating
at the basis vectors and their pairwise sums. If the quadratic form
were degenerate its kernel would contain a nonzero rational vector,
and hence a nonzero integral vector. That vector would give a
constant map, contrary to uniqueness in \eqref{elliptic}. The
minimum on the unit sphere is positive.
\end{proof}

\begin{prop}[A stage bound with no arithmetic height]\label{stagebd}
There is an integer $B_0\ge1$ independent of $s,K$ with the following
property. Suppose $K\in\K$, $s\in\N$, and there is a length-$N$
ordinary or weighted split list for $H_s$ over $K(C)$ of cost at
most $H$. Then for some $a\in S(K)$ and $h\in\N$,
\begin{equation}\label{bound}
               (s,a)\in U_h,\qquad h\le B_0\sqrt{1+H}.
\end{equation}
\end{prop}
\begin{proof}
First suppose $K/\Q$ is finite. Theorem~\ref{comparison} gives a
section over $E_s(K)$ of projective degree at most $A(1+H)$.
Its elliptic coordinate has degree at most $A'(1+H)$ for a
fixed $A'$. For instance, embed $D$ by $3[O]$ and use the fixed
coordinate formulas of $\rho_D$ on finitely many charts of $Y$
in Lemma~\ref{bounded}. The projective degree for this embedding
is $3\delta$.

Apply Lemmas~\ref{read} and \ref{positive}. We have
$\|z\|^2\le A'(1+H)/\lambda_0$, and the stage $\ell(z)$ is bounded
by a constant times $1+\|z\|$. Lemma~\ref{decode} forces $t=s$
and $a\in S(K)$. Increasing an integer $B_0$ once gives
\eqref{bound}.

For an arbitrary $K$, a given finite list of rational functions
descends to some $K_0(C)$ with $K_0/\Q$ finite inside $K$.
The equalities descend by injectivity. The cost is unchanged by
extending constants, and $S(K_0)\subseteq S(K)$. The constants in
the proof were uniform in $K_0$.
\end{proof}

\section[Growth of minimum degrees]{Growth of minimum degrees}
\label{sec:growth}

For $\nu=\ww$ or $\ttn$ define a total nondecreasing function by
\begin{equation}\label{running}
 M_\nu(x;K)=
 \max\bigl(\{0\}\cup
 \{h_\nu(s;K):0\le s\le x,\ r_s(K(C))=N\}\bigr).
\end{equation}
The unsuccessful indices have been left out. All the forms have
short lists of length at most $N+1$ even over $\Q$ by
Theorem~\ref{gan}(c). The possible cost concerns dropping that
one extra term.

\begin{thm}\label{growth}
For each $K\in\K$ and every total computable function
$f:\N\to\N$, both $M_{\ttn}(x;K)$ and $M_{\ww}(x;K)$ eventually
exceed $f(x)$. The starting point can be taken independent of $K$.
For $K=L_X$ in \eqref{signedfield} the conclusion also holds for
every total $X$-computable $f$, with a starting point allowed to
depend on $X$ and the program for $f$.
\end{thm}

\begin{proof}
For the first statement fix a machine printing precisely the
seeds $(i,1)$, in order $i=0,1,\ldots$, but delaying each one
until it has taken more than
\begin{equation}\label{wait}
            D_i=(i+1)^2
                \left(1+\max_{0\le j\le i^2} f(j)\right)^2
\end{equation}
steps. It can simply compute this integer afresh and wait for
more than that many steps before writing the seed. Computability
and totality suffice. Let $e$ be its fixed index and put
$s_i=\lambda(e,i)$. All these parameters succeed for every $K$.
By \eqref{stage}, any $(s_i,a)\in U_h$ has $h>D_i$, including
the consequences of admissibility.

For $s_i\le x<s_{i+1}$ and all sufficiently large $i$ we have
$x\le i^2$ since $s_i$ depends affinely on $i$. Apply
Proposition~\ref{stagebd} to an ordinary list of least cost $H$
at $s_i$. Then
\[
 B_0\sqrt{1+H}>D_i\ge(i+1)^2(1+f(x))^2 .
\]
It follows that $H>f(x)$ for all sufficiently large $i$.
Take the running maximum and use \eqref{costorder}. The bound
involves no constant depending on $K$.

For the relative assertion fix a program for $f$ with oracle $X$.
Construct an ordinary enumerator by searching over all $i$ and
finite assignments $\theta$ as in Theorem~\ref{rel}. Dovetail the
simulations for inputs $0,\ldots,i^2$ under each assignment. Abort a
trial if it makes an unspecified query. If all these computations
terminate, calculate \eqref{wait} from their outputs. Perform more
than that many waiting steps in this trial before printing
$(i,a_{I_\theta})$. Dovetail the waiting steps as well so that
every completed trial eventually prints. Use the index of this
ordinary machine for $e$.

For the actual oracle $X$, each $i$ uses only finitely many queries
on the specified finite range. Thus there is a successful trial
with $\theta$ consistent with $X$. Equations \eqref{kummer2} and
\eqref{signedfield} imply that $s_i$ succeeds over $L_X(C)$.
Conversely a printed seed for $i$ whose radicand has a square root in
$L_X$ comes from an assignment consistent with $X$. The computation
in that trial has the correct outputs and must wait the full
$D_i$ of \eqref{wait}. A seed with radicand $1$ comes from the
empty assignment and satisfies the same bound. Any further
consequences of that seed are delayed by \eqref{stage}. Thus a
possibly incorrect trial on a different oracle cannot shorten the
stage in \eqref{bound}. The preceding argument now applies.
\end{proof}

\subsection{The information in a degree bound}

There is also a converse in terms of Turing degree. For functions
we use an oracle returning exact values. A pointwise upper bound
below means an integer-valued function on all $\N$.

\begin{thm}\label{degreejump}
For $\nu=\ww,\ttn$ one has
\[
   M_\nu(\,\cdot\,;\Q)\equiv_T\varnothing',
   \qquad X\oplus M_\nu(\,\cdot\,;L_X)\equiv_T X'.
\]
In the lower bounds one may replace $M_\nu$ by any pointwise upper
bound on it.
\end{thm}

\begin{proof}
For the lower bounds, given $s$ and an upper bound value $H$ at
$s$, run the finite enumeration through $B_0(1+H)$ stages. In the
rational case look for $(s,1)$. In the oracle case test whether any
listed $(s,a)$ has $a\in S(L_X)$, which is decidable in $X$ by
\eqref{kummer2}. Positive results suffice by \eqref{masterK}.
For a successful parameter Proposition~\ref{stagebd} ensures a
positive result within the prescribed range. The fixed integer $B_0$
may be included in the reduction since the construction is fixed.
Apply \eqref{ground} or Corollary~\ref{jump}.

For the upper bounds we explain how to enumerate lists of cost
at most any given $H$. It suffices to compute the degree of a
projective map on a smooth projective curve given by equations,
when the map is specified by rational functions over a number
field. In the oracle case every proposed list comes with a finite
stage of the tower, and degree can be computed there. All lists
are reached by dovetailing over stages and rational expressions.
For completeness, clear denominators and homogenize the coordinates
to forms of the same degree in a fixed projective embedding of $C$,
say of degree $b$. If $\Delta$ is the common zero scheme on the
curve, then
\begin{equation}\label{baseformula}
                   \degp(f)=b\deg C-\operatorname{length}(\Delta).
\end{equation}
Here length is the dimension of global sections over the ground
field for the zero-dimensional scheme. A nonzero coordinate is
required. In the discrete valuation ring at each closed point,
the ideal of all coordinates is generated by the local parameter
to the minimum of their orders. Removing exactly that common
divisor gives a base-point-free system, proving
\eqref{baseformula}. Length is the constant Hilbert polynomial of
the homogeneous quotient, computable by Gr\"obner bases
\cite{CLO,Eisenbud}. This calculation uses no factorization of
points into rational points.

Thus existence of a bounded-cost length-$N$ list is enumerable
in the base oracle, and the corresponding jump decides it. Use
the same jump to decide success without a cost bound. For each
of the finitely many successes through $x$ query success at cost
$0,1,\ldots$ until the first positive answer. This computes the
maximum in \eqref{running}. Finally $X\le_T X'$.
\end{proof}

The proof separates arithmetic coefficient height from degree.
For a constant direction the entries defining it can require very
long descriptions and yet the right side of \eqref{baseformula}
is zero. The lower bound on growth applies even to this permissive
cost model. In particular switching from a symmetric expression to
a tensor expression with independent slots cannot circumvent the
lower bound.

\section[Higher detection thresholds]{First detection in higher dimension}
\label{sec:high}

We now return to rank values and leave aside the degree of lists.
The test problem can be made invisible on every field of
transcendence degree below a prescribed threshold, for thresholds
at least twelve. We write $\Q^{(2)}$ for the compositum inside
$\bQ$ of all quadratic extensions of $\Q$. In this part the constant
fields $K$ range over subfields of $\Q^{(2)}$ containing $\Q$.

\begin{thm}\label{higher}
Fix $n\ge12$. There is a smooth projective geometrically integral
$n$-fold $B/\Q$ of general type, independent of $d$, such that for
every $d\ge3$ there is a pencil as in Theorem~\ref{main}(i)--(ii)
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All $r_s(L)$ agree for $\trdeg_\Q L<n$ and for every
extension $L$ of a completion of $\Q$. There is a reference $s_*$
with $r_{s_*}(L)\le r_s(L)$ over every extension of $\Q$.
\item For every $K\subseteq\Q^{(2)}$ and every $s\in\N$,
\begin{align*}
 r_s(K(B))=N
   &\quad\Longleftrightarrow\quad D_s\cap S(K)\ne\varnothing\\
   &\quad\Longleftrightarrow\quad
         (\forall L/K)\ r_s(L)=r_{s_*}(L).
\end{align*}
When these conditions fail the first possible transcendence degree
over $K$ at which the two ranks differ is exactly $n$.
\item All the local ranks over nontrivial absolute-value
completions of $K(B)$ equal $N$.
\end{enumerate}
The table theorem, finite evidence theorem and jump theorem apply
with $B$ in place of $C$.
\end{thm}

Only the construction of the pair $A\to B$ in Section~\ref{sec:compare}
must change. We continue using the tests \eqref{tests} and the
list \eqref{list}. Take $m=n$ in Theorem~\ref{li} and put $B=Y$.
A point of $Y$ over the extension $E_s(K)(Y)$ is automatic.
The task is to make existence of an $A$-point over this extension
equivalent to compressibility of $Y_{E_s(K)}$.

Here is the required geometric statement.

\begin{prop}\label{higherpair}
There is a smooth projective geometrically integral $A/\Q$ with a
morphism $\varphi:A\to Y$ satisfying the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $L$ of transcendence degree $<n$ over $\Q$,
the map $A(L)\to Y(L)$ is surjective.
\item Over extensions of completions of $\Q$ one has $p_A=p_Y$.
\item For every finite $K\subseteq\Q^{(2)}$ and $s\in\N$,
the generic point of $Y_{E_s(K)}$ has no lift to $A$ over
$E_s(K)(Y)$.
\end{enumerate}
\end{prop}

The distinction between (b) and surjectivity is deliberate. We use
a rational map from a fixed variety of dimension three to find a
point of $Y$ that lifts. We do not need to lift the originally
given point over an arbitrary local extension.

\subsection{Why a uniform local field exists}

Fix an embedding $\bQ\hookrightarrow\overline{\Q}_{11}$. Let $y$
be a closed point of $Y$ and choose an embedding of its residue
field in $\bQ$. We need one finite extension of $\Q_{11}$ that
contains the images of all $E_s(K)$, even though their global
degrees are unbounded.

\begin{lem}\label{commonlocal}
There is a number field $J\subset\bQ$ containing the chosen
residue field and $\sqrt{-1}$ with the following property. Its
completion $D$ for the fixed embedding contains all conjugates
of all finite fields $E_s(K)$ in Proposition~\ref{higherpair}(c).
\end{lem}
\begin{proof}
For $j=2,5$ the valuation and reduction modulo $11$ show that
$\Q_{11}^\times/\Q_{11}^{\times j}$ is finite, with representatives
in $\Q^\times$. Indeed principal units are $j$th powers by Hensel's
lemma, the valuation is taken modulo $j$, and a nonzero residue has
an integer lift. Adjoin to $\Q$ all roots of the $j$th-power
equations for those representatives. Include also $\sqrt{-1}$,
$\zeta_5$ and the chosen residue field. The completion contains
all square roots and fifth roots of rational numbers. Every $K$ in
(c) is contained in a field generated by finitely many such square
roots, and $T_s$ is generated by two of the fifth roots. This proves
the assertion.
\end{proof}

The extension $J$ is a field of definition for auxiliary quadratic
forms. It need not contain the global fields $E_s(K)$. Confusing
these two conditions would require a finite number field containing
infinitely many quadratic fields.

\subsection{A quadratic form with opposite behaviours}

Choose $a,\varpi\in J^\times$ such that $a$ is a unit with nonsquare
residue in $D$ and $\varpi$ has normalized valuation one. Such
choices are possible by density of $J$ in $D$ and odd residue
characteristic. Define
\[
          q_0=\langle1,-a\rangle\otimes\langle1,-\varpi\rangle .
\]
Here $\langle c_1,\ldots,c_r\rangle$ denotes the quadratic form
$\sum c_i X_i^2$. The tensor product of diagonal forms takes all
products of coefficients. A tensor product of binary forms
$\langle1,-t\rangle$ is a Pfister form. We use only the elementary
valuation properties below and a specified isotropy result.

\begin{lem}\label{twoforms}
The form $q_0$ is anisotropic over $D$. For indeterminates
$T_1,\ldots,T_n$ the form
\[
                    q_0\otimes
                    \bigotimes_{i=1}^n\langle1,-T_i\rangle
\]
is anisotropic over $D((T_1))\cdots((T_n))$. On the other hand,
for any field $L/J$ of transcendence degree at most $n-1$ and
$t_i\in L^\times$, the form
\[
                    q_0\otimes
                    \bigotimes_{i=1}^n\langle1,-t_i\rangle
\]
has a nontrivial zero over $L$.
\end{lem}

\begin{proof}
The form $x^2-a y^2$ on $D$ takes only values of even valuation
on nonzero pairs. To see this, extract the common lowest power of
a uniformizer from the pair and reduce the primitive pair modulo
that uniformizer. The residue is nonzero by choice of $a$.
An equality of two such values, one multiplied by $\varpi$, can
therefore occur only when both pairs are zero. This proves
anisotropy of $q_0$.

If $q$ is anisotropic over $L_0$, the same extraction of the
lowest power shows that $q$ has values of even valuation on nonzero
vectors over $L_0((T))$. Hence $q\perp(-T)q$ is anisotropic.
Induction proves the iterated Laurent series assertion. This
argument is a special case of the familiar residue-form criterion
\cite{Lam}.

For the opposite assertion descend the $t_i$ to the finitely
generated field $J(t_1,\ldots,t_n)$ of transcendence degree
$r\le n-1$. Poonen \cite[Proposition A.3]{Poonen} gives the following
form of the isotropy bound over a number field containing
$\sqrt{-1}$. Over a finitely generated extension of transcendence
degree $r$, a product of at least $r+2$ binary Pfister factors
tensored with a diagonal quadratic form of dimension at least two
is isotropic. Take $n+1$ binary factors, which is at least $r+2$,
and use the last binary form as the diagonal quadratic form.
A nontrivial zero in that subfield stays nontrivial in $L$.
\end{proof}

\section[Boundary and generic points]{The boundary and the generic point}
\label{sec:boundary}

\subsection{Transverse numerator and denominator divisors}

Choose rational functions $t_i$ on $Y$ such that the $t_i$ are
regular parameters at $y$ and
\[
                   \operatorname{div}(t_i)=D_i^+-D_i^- ,
\]
where the $2n$ divisors together have geometric simple normal
crossings. We include the construction to address the case in
which both numerator and denominator vanish at a point.

\begin{lem}\label{bert}
The indicated choice is possible with all the $t_i$ defined
over $\Q$. Every $D_i^+$ is smooth and passes through $y$.
Every $D_i^-$ is smooth and avoids $y$.
\end{lem}
\begin{proof}
Take a very ample bundle on $Y$ and a high power of it. The
subsystem of sections vanishing at the reduced closed point $y$
separates first-order terms at all geometric points of the orbit
of $y$, and separates values and first-order terms away from
that orbit. For the first assertion use surjectivity of restriction
to the finite scheme given by the square of the ideal of $y$,
by Serre vanishing. For the second, take a high power for which
the ideal of $y$ twisted by this power is generated, and multiply
by sections of a very ample bundle. Off $y$ a section of the
first factor nonzero at the given point times the very ample
system separates first jets. These properties persist on increasing
the power \cite[Chapters II--III]{Hartshorne}.

Choose $n$ numerator sections with independent differentials at
the orbit, and $n$ denominator sections avoiding it. Each choice
can be made transverse off the orbit to all smooth strata of the
divisors chosen previously. This follows from Bertini in
characteristic zero or by counting first-jet conditions on each
stratum \cite{Stacks}. More explicitly, on a smooth stratum of
dimension $r$ the incidence of a point and a section vanishing
to first order along the stratum has codimension $r+1$ in the
section factor, hence its image has proper closure. There are
only finitely many strata at each step. Independence at the
orbit is an additional open condition, attainable by the first
restriction statement. All these requirements define nonempty
opens over $\Q$, which have rational points in the parameter
spaces of sections. Their ratios are the required $t_i$.
\end{proof}

Let $U$ be the complement of the $2n$ divisors. Over $U_J$ take
the projective quadric bundle of the form
\begin{equation}\label{pf}
                q(t)=q_0\otimes
                     \bigotimes_{i=1}^n\langle1,-t_i\rangle .
\end{equation}
It is smooth with geometrically integral fibres, since every
coefficient is nonzero and the rank is $2^{n+2}$. Take its
restriction of scalars along $U_J\to U$ and denote the result
by $W\to U$. Formation of this restriction of scalars is legitimate
for projective schemes here \cite[Section 7.6]{BLR}. Alternatively,
over a Galois splitting field take the product indexed by embeddings
of $J$. The natural permutation of the factors together with their
field conjugations is descent data, and the product of the
polarizations descends. Thus $W$ is projective over $U$. The
product description shows that it is smooth with geometrically
integral fibres. Its total space is smooth and geometrically
integral, using that the base is smooth and geometrically integral
and all fibres are nonempty and geometrically integral.

Take a projective closure over $Y$, with the reduced structure,
and resolve it preserving $W$ \cite{Hironaka}. One can use an
embedding of $W$ over $U$ into $U\times\PP^M$ and close in
$Y\times\PP^M$, since the quasi-projective base permits twisting
a relative embedding by an ample bundle from the base. More
explicitly, a vector bundle used for a projective bundle embedding
can, after such a twist on its dual in the lines convention, be
embedded in a trivial bundle. We obtain a smooth projective
geometrically integral variety $A$ with a morphism
$\varphi:A\to Y$ restricting over $U$ to $W\to U$.

\subsection{Lifting boundary points}

\begin{lem}\label{arc}
For every field $L/\Q$, every $L$-point of $Y$ on the union of the
divisors lifts to an $L$-point of $A$.
\end{lem}
\begin{proof}
Work at the indicated rational point of $Y_L$. Choose parameters
$x_1,\ldots,x_n$ in its completed local ring
$L[[x_1,\ldots,x_n]]$ such that $x_1,\ldots,x_r$ are local equations
of the boundary divisors through the point. The simple normal
crossing condition provides these parameters. Each $t_i$ in the
fraction field of this ring is a unit times a monomial in those
$r$ parameters with exponents $0,1,-1$. At least one $t_j$ has
a nonzero exponent. A parameter in that monomial appears with
exponent $1$ or $-1$.

Define an arc over $L[[T]]$ by sending $x_l$ to $c_l T^2$ for
$1\le l\le r$, and sending the remaining parameters to zero.
All $c_l$ are nonzero. For the chosen monomial of $t_j$, choose
all constants but one to be $1$ and use a parameter of exponent
$1$ or $-1$ to make the leading coefficient of $t_j$ equal to $1$.
The unit contributes its nonzero residue. The same choice works
when both $D_j^+$ and $D_j^-$ pass through the point, since their
parameters are independent. The arc is a morphism to $Y$ by
restriction from the completion to the local ring, and its generic
point is in $U$.

The resulting $t_j$ in $L((T))$ has even valuation and leading
coefficient $1$. It is a square by Hensel's lemma, applied to its
unit part. The binary form $\langle1,-t_j\rangle$ is therefore
isotropic and so is \eqref{pf} in every field factor after adjoining
$J$. By the definition of $W$ the generic arc lifts to $W$.
Properness of $A\to Y$ extends the lift over $L[[T]]$. Restrict
to the special point.
\end{proof}

\subsection{The two point comparisons}

\begin{proof}[Proof of Proposition~\ref{higherpair}(a) and (b)]
At an $L$-point of $U$ with $\trdeg_\Q L<n$ every field factor of
$L\otimes_\Q J$ has transcendence degree less than $n$ over $J$
using its given embedding. Lemma~\ref{twoforms} supplies a point
of the quadric in each factor. Thus there is a lift to $W(L)$.
On the boundary use Lemma~\ref{arc}. This proves surjectivity
under the transcendence degree condition.

Now let $L$ be any extension of a completion of $\Q$. By the
construction in \cite[Proposition 7.1(i) and proof of
Theorem 1.1]{Li} there is a fixed Severi--Brauer surface $P_*$
and a rational map
\[
                         C\times P_*\rat Y .
\]
Moreover a $C$-point in such a field supplies a $P_*$-point,
by the map to the auxiliary curve and \cite[Lemma 4.1]{Li}.
If $Y(L)$ is nonempty, projecting to $C$ therefore yields a
point of the product over $L$. It descends to a subfield $L_0$
with $\trdeg_\Q L_0\le3$. For example, take the residue field of
the image point on the three-dimensional product with its induced
embedding in $L$. That product is smooth and geometrically integral,
so Lemma~\ref{ln} gives a $Y$-point over $L_0$. Since $3<n$, part
(a) gives an $A$-point over $L_0$, and hence over $L$. The reverse
implication follows from $\varphi$.
\end{proof}

\subsection{The generic obstruction}

\begin{proof}[Proof of Proposition~\ref{higherpair}(c)]
Write $E=E_s(K)$ with $K$ finite as in the assertion. Choose the
embeddings of $J,E$ into the common field $D$ of
Lemma~\ref{commonlocal}. The generic point of $Y_E$ lies in $U$.
A lift would give zeros of \eqref{pf} over every field factor of
$J\otimes_\Q E(Y)$. One such factor embeds in $D(Y)$, by the
unital homomorphism from that product to $D(Y)$ induced by the two
embeddings. Geometric integrality ensures that the indicated map
on function fields is an inclusion.

The chosen point $y$ gives a $D$-point with regular parameters
$t_1,\ldots,t_n$. Complete there to embed
\[
                 D(Y)\ \lhook\joinrel\longrightarrow\
                           D((t_1))\cdots((t_n)).
\]
The proposed zero would persist in this field, contradicting
Lemma~\ref{twoforms}. This proves the generic nonlifting assertion.
\end{proof}

\section[Compression and rank]{Compression and rank over the higher-dimensional field}

Generic nonlifting is weaker than the absence of all
$E(Y)$-points. A point could project to a proper subvariety or to a
different generic parametrization of $Y$. We now account for both
possibilities.

\begin{lem}\label{bir}
Every dominant rational self-map of a smooth projective
geometrically integral variety of general type in characteristic
zero is birational.
\end{lem}
\begin{proof}
Use a multiple $mK_Y$ of the canonical class whose complete
linear system gives a birational map onto its image, available
by bigness of $K_Y$ \cite{Lazarsfeld}. One can work over an
algebraic closure to check degree. A dominant rational self-map
$f$ is generically finite and separable. It is defined outside a
subset of codimension at least two by properness at the
codimension-one points of the normal source. More explicitly, at
each such point its extension to the discrete valuation ring
spreads to a morphism on a neighbourhood.

On this domain pullback of pluricanonical forms is regular via
the determinant of the differential. The pullback extends across
the remaining subset by normality and invertibility of the
pluricanonical sheaf. It gives an injective linear endomorphism of
the space of global sections by separability, hence an isomorphism.
On the open where the differential is nonsingular this induces
a projective linear transformation intertwining the pluricanonical
map and its composite with $f$, since every section acquires the
same Jacobian factor. The transformation takes the image closure
onto itself by dominance. Thus $f$ is birational on this model,
so its degree is one. Degree one also gives the rational inverse
over the initial field.
\end{proof}

\begin{prop}\label{complift}
For every finite $K\subseteq\Q^{(2)}$ and $E=E_s(K)$ one has
\[
                A(E(Y))\ne\varnothing
                \quad\Longleftrightarrow\quad
                       \cdim(Y_E)<n .
\]
\end{prop}

\begin{proof}
A rational compression gives a point of $Y$ over $E(Y)$ whose
image has residue field of transcendence degree below $n$. Part
(a) of Proposition~\ref{higherpair} lifts that point over the
residue field. Base change yields an $E(Y)$-point of $A$.

Conversely, if $Y_E$ is incompressible, an $E(Y)$-point of $A$
gives a rational map $g:Y_E\rat A_E$ for which $f=\varphi_E g$ is
dominant. The variety $Y_E$ is of general type by
Theorem~\ref{li}. Lemma~\ref{bir} gives a rational inverse of
$f$. Then $g f^{-1}$ lifts the generic point, contrary to
Proposition~\ref{higherpair}(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{higher}]
For finite $K\subseteq\Q^{(2)}$, $[E_s(K):\Q]$ is prime to three.
Apply Theorem~\ref{li}(b), Proposition~\ref{complift} and
Lemma~\ref{decode} to obtain
\[
                 A(E_s(K)(Y))\ne\varnothing
                 \quad\Longleftrightarrow\quad
                  \epsilon_s(K)=1 .
\]
For infinite $K$ in this class use descent of the point or of its
finite square-root witness to a finite subextension. Hence this
equivalence holds throughout the indicated class. It is unnecessary
to assert birational rigidity over any infinite compositum to make
this passage.

Use $B=Y$ and $\varphi:A\to B$ in Proposition~\ref{affinedetect}.
The preceding equivalence substitutes for \eqref{secteq}.
Theorem~\ref{gan} gives the pencil, the two rank values, the common
geometric scheme after base change and the analogue of
\eqref{masterK}. The argument using $s_*$ works unchanged, since it
uses $K=\Q$. The class of fields of transcendence degree below $n$
is stable under finite extensions, as is the class of extensions of
completions of $\Q$. Proposition~\ref{higherpair}(a),(b) and
Proposition~\ref{affinedetect} give (i). The hypothesis and conclusion
of Proposition~\ref{everyplace} now give (iii). In a failed comparison
$K(B)$ witnesses the difference, and (i) precludes every field of
smaller transcendence degree. This proves (ii).

The proofs of Theorems~\ref{table}, \ref{finite} and \ref{rel} and
Corollary~\ref{jump} use only the formula in (ii) on multiquadratic
fields together with the enumeration and the elementary square
class calculation. They therefore apply here too. In particular
both values are attained over $\Q(B)$, so the direction is nonzero.
\end{proof}

\section[Common splitting extensions]{Two common splitting extensions and index one}
\label{sec:index}

For the curve case there is a further consequence of the special
geometry of Li's construction. A local-global discrepancy for
rational points can sometimes be accounted for by a nontrivial
index. Here the discrepancy occurs with index one. We will prove
more by exhibiting two extensions that work for all the parameters
at once.

\begin{thm}\label{splitext}
For the curve $C$ and the pencils of Theorem~\ref{main}, let
$K\in\K$ and $F=K(C)$. There are extensions $F_2,F_3$ of $F$ of
respective degrees two and three, independent of $s$ and $d$, such
that for $j=2,3$,
\[
             r_s(F_j)=N\qquad\text{for every }s\in\N.
\]
The quadratic extension comes from a geometrically integral cover
of curves over $\Q$, and the cubic extension changes only the
constants. When $r_s(F)=N+1$, the unordered length-$N$ scheme over
$F$ and every smooth projective model of it have closed points of
degrees two and three but no rational point. They have a zero-cycle
of degree one.
\end{thm}

\begin{proof}
In the notation of \cite[Proposition 7.1(i)]{Li} there is a
geometrically integral double cover $C'\to C$ defined over $\Q$
with a rational map $C'\rat Y$. The cover is given by a square
root of a function with a simple zero at a mark. In particular
it remains of degree two after extension of the constants, since
the order at a geometric point over the mark is odd. Take
\[
                           F_2=K(C').
\]
Evaluation of the rational map at the generic point gives a
$Y$-point over $F_2$. Projection gives a $C$-point there. This
same $Y$-point survives in every field factor of $F_2\otimes_\Q T_s$,
so \eqref{master} gives the assertion for $F_2$.

By the construction of $C$ in \cite[Section 5.1]{Li} there is a
closed point of degree three. Write $M$ for its residue field.
A cubic defining polynomial of $M$ stays irreducible over $K$.
Otherwise it has a root in $K$, which would contain a cubic
subextension of $\Q$. Geometric integrality then shows that
\[
                       F_3=(KM)(C)
\]
is a degree-three extension of $F$. The point on $C$ over $M$
gives a $Y$-point over $M$ by Theorem~\ref{li}(a). This gives
the assertion over $F_3$ by the same argument as for $F_2$.
In fact $M$ already suffices for all the decompositions of minimum
length, without a function field.

If $r_s(F)=N+1$, there are no unordered $F$-points and no
$F$-points on the smooth projective models by
Corollary~\ref{smoothmodels} and the rank criterion. Over either
of the two extensions there are points on all these varieties.
The image of an $F_j$-point has degree dividing the prime $j$.
Since there are no points of degree one, these degrees are $2$
and $3$. Subtracting the first closed point from the second as
cycles gives degree one.
\end{proof}

The argument applies also to the ordered weighted lists, and to the
ordered ordinary tensor lists in the nonzero simple-tensor cone.
It does not turn a formal difference of cycles into an effective
cycle. That distinction persists even though both lists may be
chosen over the same two extension fields for every negative
instance. The common upper bound on splitting degrees is consistent
with the lower bound on degrees of rational directions. The latter
bound in Section~\ref{sec:growth} concerns decompositions over $F$
itself.

There is a separate restriction on lowering rank by changing only
constants. Take a machine printing no pairs at all. For the
progression $s=\lambda(e,i)$ associated to it,
\[
                   r_s(K(C))=N+1
                   \qquad\text{for every }K\in\K .
\]
Thus no quadratic extension of the rational constants lowers
the rank for these parameters. The quadratic extension of function
fields in Theorem~\ref{splitext} works because it changes the curve.
The cubic extension escapes the prime-to-three hypothesis. This
example also shows that the independence of $s$ over algebraic
extensions of $\Q$ in Theorem~\ref{main} is consistent with markedly
different behaviour after adjoining the generic point of $C$.

\section[Scope and further questions]{Scope and further questions}

The restrictions responsible for the construction can be localized
in the proof.

\paragraph{The curve.}
The index excludes constant maps at the decoding fields and the genus
forces a nonconstant self-map to be invertible. A smooth projective
curve with a rational point cannot replace $C$ while preserving the
same contrast between all ranks over $\Q$ and the ranks over the
function field for these smooth proper point predicates. Indeed a
rational map to a proper target would specialize at the point by
Lemma~\ref{ln}. The corresponding assertion for arbitrary systems
of affine equations would require separate hypotheses.

\paragraph{The two ranks.}
The rank theorem uses the construction in \cite{Waring} both for
the lower bound on ordinary tensor length and for sufficiency of an
affine point for a weighted list. The consequences involving
$\mathcal M_N$ concern only the whole unordered weighted scheme
at the geometric minimum. There is no assertion here that the two
decomposition schemes for ordinary and weighted lists coincide, or
that length-$N+1$ schemes have a common geometric type.

\paragraph{The range of dimensions.}
The number twelve comes from the range of the section and
compression theorem. The comparison by quadratic forms uses
$3<n$ for its treatment of extensions of completions. It would be
interesting to find geometric inputs giving all thresholds between
one and twelve, with the local rank assertion retained.

\paragraph{The size of witnesses.}
The quantitative conclusion uses the special elliptic coordinate of
\cite{Li}. More generally, Theorem~\ref{comparison} compares the cost
of finding directions with the degree of a map to a projective
target. When a point-existence construction has no evident elliptic
coordinate it is a separate question whether small-degree maps
supply a computable bound on discovery times. Even for the present
pencil it would be useful to determine how small the dimension
of $V$ and the lower rank $N$ can be made for cubics.

\paragraph{Provenance.}
Generative AI developed the mathematical arguments, prepared the
manuscript and assisted with literature searches and internal
checks under the contributor's direction. No human authorship,
independent expert verification or formal proof is claimed.

\end{document}